\documentclass[11pt,letterpaper]{amsart}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks,pdftitle={Villani's eternal solution problem for the homogeneous Boltzmann equation for Maxwell molecules}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathcal M}
\newcommand{\PP}{\mathbb P}
\title[The eternal solution problem for Maxwell molecules]{Villani's eternal solution problem for the homogeneous Boltzmann equation for Maxwell molecules}
\date{December 29, 2026}
\renewcommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace\ignorespaces}
\makeatletter
\@ifclassloaded{amsart}{%
  \author{Ian D'Ambrosio}
  \let\nth@setauthors\@setauthors
  \def\@setauthors{\nth@setauthors
    {\par\nobreak\smallskip\centering\normalfont\small Nth Research Collective\par}}
}{%
  \author{Ian D'Ambrosio\\ Nth Research Collective}
}
\AtBeginDocument{\@ifpackageloaded{hyperref}{\hypersetup{pdfauthor={Ian D'Ambrosio}}}{}}
\makeatother
\begin{document}
\begin{abstract}
Every nonnegative ancient solution of the spatially homogeneous Boltzmann
equation for Maxwell molecules with finite mass and energy is stationary.
At positive mass it is a Maxwellian or a point mass.
This answers Villani's 2002 question for Maxwell molecules in dimensions
$d\ge2$, for angular measures with finite second angular moment and
nonzero deflection rate. We allow measure solutions and require no angular cutoff.

We also approximate the entire velocity law at large times in quadratic
Wasserstein distance, uniformly over initial laws of fixed mass, momentum
and energy. We follow a unit of energy through collisions with partners
at rest. Its speed determines the temperature of the Gaussian part of
the approximation. Its direction and speed together describe the remaining
fast particles.

For entropy solutions we extend rigidity to noncutoff soft and hard
Boltzmann potentials and to the Landau equation with soft potentials
of exponent $-g$, $0<g<4$, including Coulomb interactions.
We require the entropy inequality from almost every starting time to
every later time. We do not prove existence for hard potentials.
For soft interactions of exponent $-g$, $0<g<4$,
we propagate moments uniformly in time. Under a fixed moment bound of
order $2+q$, $q>0$, we determine the sharp worst-case coefficients of
$t^{-q/g}$ for relative entropy and squared quadratic Wasserstein distance.
\end{abstract}
\maketitle

\section{The eternal solution problem}
Can a homogeneous gas outside equilibrium have an infinite past?
An answer for a fixed initial gas does not suffice. To observe the same
gas today after a longer evolution, we have to start from a different law.
That law can put nearly all its energy at arbitrarily high speeds.

Villani states the proposed conclusion in his 2002 review
\cite[p.~45 of the author version]{Vhand}:
\begin{quote}
let $f=f(t,v)$ be a solution of the Boltzmann equation for $v\in\mathbb R^N$,
$t\in\mathbb R$, with finite kinetic energy. Then $f$ is a Maxwellian,
stationary distribution.
\end{quote}
The English translation describes his thesis work as follows \cite[\S6.8]{Vtime}:
\begin{quote}
The first is the classification of eternal solutions of Boltzmann's
equation : I tried to in my doctoral thesis that, at least for the
spatially homogeneous Boltzmann equation with Maxwellian molecules,
there do not exist eternal solutions with finite energy.
\end{quote}
The translation drops a verb. Villani says that he had tried to show
this in his thesis (``j'avais tent\'e de montrer'', French version,
\href{https://seminaire-poincare.pages.math.cnrs.fr/villani.pdf}{\S6.9}). He obtained partial
results, but the question remained open: ``the conjecture is still viable''
\cite[\S6.8]{Vtime}.
Stationary Maxwellians themselves exist for all time. We take the earlier
formulation, with its equilibrium exception, as the question.
We require nonnegativity. We only need the solution on a past half-line.

\subsection*{Where the energy goes}
Fix a unit vector $e$ and let $R>1$. The probability law
\[
 F^R=(1-R^{-2})\delta_0+\frac{\delta_{Re}+\delta_{-Re}}{2R^2}
\]
has mean zero and mean squared speed one. It converges weakly to $\delta_0$.
The energy measure $|v|^2 F^R(dv)$, in contrast, assigns half its mass
to each of the two beams.

Consider a collision of a beam particle with a particle at rest.
If the relative velocity turns through a right angle, both outgoing
speeds equal $R/\sqrt2$. Follow either outgoing particle with probability
one half. Repeat with a fresh resting partner at each collision.
For right-angle collisions at unit rate, the speed after time $T$ is
$R2^{-N_T/2}$, where $N_T$ has the Poisson law of mean $T$.
The fraction of the initial energy that this model brings to speed at most
one is therefore
\[
 p(F^R,T)=\PP\{N_T\ge 2\log_2 R\}.
\]
The model is linear. The actual gas does not supply resting partners
at every collision. The point of the approximation theorem is that this
model still predicts the energy of the Gaussian part, even for $R=R(T)$.

For probabilistic methods and probability metrics in the Maxwell case,
see Tanaka~\cite{Tan} and Toscani and Villani~\cite{TV}.
Carlen and Lu~\cite{CL} relate slow convergence for Maxwell molecules
to the energy in the tail. Here the initial
law can change with the observation time. Convergence to equilibrium
for each fixed law does not answer this question.

Sections 2--5 give the complete Maxwell argument. What changes when
the collision frequency depends on speed? For soft potentials a fast
particle collides less often. Sections 6--11 track its energy until it
returns to ordinary speeds. This gives a bound on each finite moment
above order two that does not grow with time (Theorem~\ref{moments}).
Section 12 treats hard potentials. Section 13 identifies the corresponding
energy process for the Landau equation. These extensions require an
entropy inequality on time intervals.

For the role of slowly growing bounds in convergence to equilibrium,
see Toscani and Villani~\cite{TV00}. Here we ask a quantitative question.
How much energy can still be travelling at high speed under a fixed
moment bound? Section 14 uses this question to obtain sharp constants
for entropy and squared transport distance (Theorem~\ref{budget}).
Section 15 constructs solutions for the examples that attain the bounds
asymptotically.

\section{Maxwell molecules}\label{setup}
Let $d\ge2$. A collision preserves the sum of the velocities and turns
their difference $u=v-w$ through an angle $\theta$. For $u\ne0$ put
$k=u/|u|$. Choose $\omega$ uniformly on the unit sphere of $k^\perp$.
In dimension two this means two equally likely signs. Set
\[
 \sigma=k\cos\theta+\omega\sin\theta,\qquad
 v'=\tfrac12(v+w+|u|\sigma),\qquad w'=v+w-v'.
\]
For $u=0$ leave both velocities unchanged. Exchanging the outputs lets
us fold the angles onto $(0,\pi/2]$. The angular rate $\beta$ is a
positive measure on this interval, including the azimuthal surface factor.
We assume only
\begin{equation}\label{angle}
 0<B_2:=\int\theta^2\,\beta(d\theta)<\infty.
\end{equation}
An angular cutoff means $\int\beta(d\theta)<\infty$.

\begin{defn}
A Maxwell solution on an interval $I$ is a narrowly continuous family
of finite nonnegative measures $F_t$ on $\R^d$ with finite second moment
at each time. Write $\Delta\psi=\psi(v')+\psi(w')-\psi(v)-\psi(w)$.
For every $a<b$ in $I$ and every $\psi\in C_c^\infty(\R^d)$ we require
\begin{equation}\label{weak}
 \int\psi\,d(F_b-F_a)=\frac12\int_a^b\iint F_t(dv)F_t(dw)
 \int\mathbb E_\omega\Delta\psi\,\beta(d\theta)\,dt .
\end{equation}
Take the azimuthal average first. Narrow continuity means continuity
against all bounded continuous functions. We call a solution ancient if
$I$ is unbounded below.
\end{defn}

\begin{thm}[Ancient Maxwell solutions]\label{anc}
Every ancient Maxwell solution is constant in time. It is zero, a positive
multiple of a point mass, or a positive multiple of a Gaussian with
covariance $a\,\mathrm{Id}$ for some $a>0$.
\end{thm}

Lu \cite{Lu} proved equilibrium for backward solutions with angular
cutoff when the initial datum has a finite moment of some order above two.
Theorem~\ref{anc} removes both restrictions. Bobylev and Cercignani
\cite{BC} ruled out positivity for non-Maxwellian eternal solutions with
all moments finite. They also constructed eternal solutions of infinite
energy. Their later work \cite{BC03} treats finite-energy eternal solutions
without requiring positivity and high-energy asymptotics for certain
classes of elastic solutions. Here nonnegativity is essential to our
argument. We use it to sample velocities in proportion to their energy.

\paragraph{Scope beyond Maxwell molecules.}
Theorems~\ref{entropyprofile}, \ref{hard} and~\ref{landau} concern
densities with conserved mass, momentum and energy. On every time
interval we require the entropy inequality from almost every starting
time to every later endpoint. We do not deduce this property from an
inequality based only at time zero. For soft Boltzmann and Landau
interactions, Section~\ref{existence} constructs such solutions from
normalized finite mixtures of nondegenerate isotropic Gaussians with
arbitrary centers. This includes the data that attain the sharp rate
asymptotically. For hard potentials we prove rigidity for the stated
solution class without asserting a general existence theorem.

\subsection{Conservation without a local energy bound}
The equation tests only compactly supported functions. Before normalizing
the gas, we must exclude a loss of energy even at an isolated time.

\begin{lem}\label{conservation}
Mass, momentum and energy are constant on $I$.
\end{lem}
\begin{proof}
Fix a compact subinterval $J$. Mass is bounded there by narrow continuity.
Write $E(t)=\int |v|^2 F_t(dv)$. First suppose $E$ is bounded on $J$.
For $h=v'-v=w-w'$ we have
\[
 \mathbb E_\omega h=\tfrac12(\cos\theta-1)u,
 \qquad |h|^2=|u|^2\sin^2(\theta/2).
\]
The linear term of the pair increment is
$(\nabla\psi(v)-\nabla\psi(w))\cdot h$. The two Taylor remainders
together cost at most $\|D^2\psi\|_\infty |h|^2$. Thus
\begin{equation}\label{averaged}
 |\mathbb E_\omega\Delta\psi|\le
 C\|D^2\psi\|_\infty\theta^2|u|^2 .
\end{equation}
Multiply each of $1,v_j,|v|^2$ by $\chi(v/L)$, where $\chi$ is smooth,
compactly supported and equal to one near zero. Their Hessians remain
bounded uniformly for $L\ge1$ by the product rule. The right side of
\eqref{averaged} is integrable in \eqref{weak} since
$|u|^2\le2(|v|^2+|w|^2)$. Each uncut pair increment vanishes.
Dominated convergence on both sides proves conservation on $J$.

Now drop the bound. Let $K\subset J$ consist of points where $E$ is not
locally bounded relative to $J$. On each component of $J\setminus K$,
$E$ is locally constant by the preceding argument, hence constant.
This value extends to each endpoint in $J$. Indeed, adjoining the endpoint
still gives bounded energy because its individual energy is finite.
Apply the bounded case between any interior point and that endpoint.

Suppose $K$ is nonempty. It is compact. The functions
\[
t\mapsto\int\min(|v|^2,n)F_t(dv)
\]
are continuous and increase to $E$.
Thus the closed sets $K\cap\{E\le n\}$ cover $K$. By the Baire category
theorem some relative neighborhood $U$ in $J$ of a point $x\in K$
satisfies $E\le n$ on $U\cap K$. Take $U$ to be an interval.
For any $y\in U\setminus K$, the first point of $K$ from $y$ towards
$x$ lies in $U$. The endpoint argument gives $E(y)\le n$ as well.
This contradicts $x\in K$. Hence $E$ is locally bounded throughout $J$,
and compactness gives the bound needed above.
\end{proof}

For positive mass $M$, divide the measure by $M$ and use time $Mt$.
Subtract the constant mean velocity. If the resulting mean squared speed
vanishes, the original measure is a fixed point mass of weight $M$.
Otherwise divide velocities by the root mean squared speed. This dilation
leaves the Maxwell collision rate unchanged. We henceforth use
\begin{equation}\label{norm}
 \int dF_t=1,\qquad \int v\,dF_t=0,\qquad \int |v|^2\,dF_t=1.
\end{equation}
Write $\M_p$ for the centered Gaussian of covariance $(p/d)\mathrm{Id}$,
with $\M_0=\delta_0$.
\subsection{A uniform approximation of the velocity law}
Let $F=F_0$ satisfy \eqref{norm}. Draw a velocity from the probability
measure $e_F(dv)=|v|^2 F(dv)$. This samples a unit of energy rather than
a particle. At each collision with a resting partner, follow one output
with probability equal to its share of the energy. Thus at $v=rk$,
with $r>0$ and $|k|=1$, put $c=\cos(\theta/2)$ and $s=\sin(\theta/2)$.
The two choices at angular rate $\beta(d\theta)$ are
\begin{equation}\label{tag}
 \begin{array}{ll}
 v_+=rc(ck+s\omega) &\text{with probability }c^2,\\
 v_-=rs(sk-c\omega) &\text{with probability }s^2.
 \end{array}
\end{equation}
Use the same transverse distribution as in \eqref{weak}. We define the
law $\eta_T$ of this tag at time $T$ by angular truncation below.
The predicted thermal fraction is
\begin{equation}\label{temp}
 p=p(F,T)=\eta_T\{|v|\le1\}.
\end{equation}
To recover particle mass from the remaining energy, divide by squared
speed. Take independent $X,Z$ with laws
\begin{equation}\label{proxy}
 X\sim\M_p,\qquad Z\sim\nu_T+(1-\nu_T(\R^d))\delta_0,
 \qquad \nu_T(dv)=\mathbf1_{\{|v|>1\}}|v|^{-2}\eta_T(dv).
\end{equation}
The threshold ensures that $\nu_T$ has mass at most one. Independence
and centering of $X$ give $\mathbb E|X+Z|^2=p+(1-p)=1$.
For $j=1,2$, let $W_j$ denote the infimum of
$(\mathbb E|U-V|^j)^{1/j}$ over couplings of the two laws.

\begin{thm}[Uniform Maxwell profile]\label{prof}
Fix $d$ and $\beta$ as in \eqref{angle}. As $T\to\infty$,
\begin{align}
 W_2(F_T,\operatorname{Law}(X+Z))&=o(1),\label{main}\\
 W_1(F_T,\M_p)&=o(1),\label{bulk}\\
 W_2^2(F_T,\M_1)&=2-2\sqrt p+o(1).\label{cost}
\end{align}
All errors are uniform over Maxwell solutions on $[0,T]$ satisfying
\eqref{norm}. In particular the initial law can depend on $T$.
\end{thm}

\begin{proof}[Proof of Theorem~\ref{anc} from \eqref{bulk}]
Normalize by Lemma~\ref{conservation}, excluding the trivial cases.
Fix $t\in I$. Along a sequence $T\to\infty$, the fractions
$p(F_{t-T},T)$ converge to some $p_*\in[0,1]$. The corresponding
Gaussians converge in $W_1$ by scaling a single Gaussian sample.
Apply \eqref{bulk} on $[t-T,t]$. Its left endpoint varies, but its
right endpoint always has the same law $F_t$. Thus $F_t=\M_{p_*}$.
Taking the second moment of this equality gives $p_*=1$. We never pass
second moments through a weak limit of the past laws.
\end{proof}

We first prove \eqref{bulk} in Fourier variables. There the tag acts
on frequencies, and its decreasing radius probes the initial law near
frequency zero. To obtain \eqref{main} we use the same tag on velocities.
This second argument retains the directions of particles that escape
every bounded set.

\section{The Maxwell tag}\label{process}
Write $y=\log r$. On the cylinder $\R\times\mathbb S^{d-1}$ use
the derivatives $\partial_y$ and $k_i\partial_{k_j}-k_j\partial_{k_i}$.
Let $\|h\|_m$ be the maximum of the supremum norms of all compositions
through order $m$, including $h$ itself. For smooth functions with all
these norms finite define
\begin{equation}\label{generator}
 Ah(v)=\int\mathbb E_\omega
 [c^2h(v_+)+s^2h(v_-)-h(v)]\,\beta(d\theta).
\end{equation}
The average in brackets has modulus at most $C\theta^2\|h\|_2$.
Indeed, the first branch translates $y$ by $\log c=O(\theta^2)$.
It moves $k$ along a great circle by $\theta/2$. The linear angular term
averages to zero since $\mathbb E\omega=0$. The great circle derivative
is a bounded linear combination of the rotation fields, with constant
coefficients along that circle. The second branch has weight
$s^2\le\theta^2/4$, regardless of the size of $\log s$.

\begin{lem}\label{sem}
The transition operators $P_t^N$ for angles $\theta\ge1/N$ converge
on the indicated functions in every norm $\|\cdot\|_m$, uniformly on
bounded time intervals. The limit is a probability semigroup $P_t$ with
\[
 \|P_t h\|_m\le\|h\|_m,\qquad
 \partial_tP_t h=AP_t h=P_t Ah.
\]
From speed $r>0$ its speed at time $t$ has law $re^{-S_t}$, where
$S$ is an increasing process starting at zero with independent stationary
increments. For $q>0$,
\begin{equation}\label{lap}
 \mathbb E e^{-qS_t}=e^{-t\lambda(q)},\qquad
 \lambda(q)=\int(1-c^{2+q}-s^{2+q})\,\beta(d\theta)>0.
\end{equation}
\end{lem}
\begin{proof}
At finite rate take Poisson collisions with the marks in \eqref{tag}.
Rotations and translations in $y$ commute with each transition operator
and generator $A_N$ by invariance of the transverse law. Differentiating
these symmetries gives the norm bound. For $M>N$, differentiating
$P_{t-b}^N P_b^M h$ and integrating over $0\le b\le t$ gives
\[
 \|P_t^M h-P_t^N h\|_m\le Ct\|h\|_{m+2}
 \int_{\theta<1/N}\theta^2\,\beta(d\theta).
\]
Here we used the averaged estimate for $A_M-A_N$ after commuting
each derivative. This proves convergence. The same estimate for the
generators passes the integrated evolution equation to the limit in
every norm. Continuity in time then gives the differential identities.

Use a common Poisson process of marks for all truncations. The losses
of log speed add, with intensity per unit time
\[
 \Pi(dz)=\int[c^2\delta_{-\log c}(dz)+s^2\delta_{-\log s}(dz)]
 \,\beta(d\theta).
\]
Since $|\log c|+s^2\le C\theta^2$, we have
$\int(1\wedge z)\,\Pi(dz)<\infty$. On bounded time intervals the small
losses have finite expected sum and the large losses are finite in number.
Thus the sums increase to a finite $S_t$. The Poisson formula at finite
rate gives \eqref{lap} by passage to the limit. Both $c,s$ lie strictly
between zero and one, which gives strict positivity.

For each starting velocity, all transition laws lie in the closed ball
of radius $r$. Every weak limit has the stated radial law, so gives zero
mass to the origin. Smooth tests supported away from zero determine the
limit uniquely. A bounded continuous cylinder test passes to this limit
by cutting off near zero, since the limiting radius is positive almost surely.
This identifies $P_t$ with integration against the limiting probability
kernel. The uniform convergence and norm bound pass the semigroup identity
to the limit on smooth tests, hence on laws.
\end{proof}

In particular $\eta_T=e_F P_T$ and
\[
 p(F,T)=\int\PP\{S_T\ge\log|v|\}\,e_F(dv).
\]
The energy measure does not charge the origin.

\begin{lem}[Spread of the log speed]\label{spread}
For every $a\ge0$ and $t\ge0$,
\[
 \sup_x\PP\{S_t\in[x,x+a]\}\le C(1+a)(1+t)^{-1/2}.
\]
\end{lem}
\begin{proof}
Fix an angular sector $[\theta_0,\pi/2]$ with $\theta_0>0$ and
positive mass $\ell$. Such a sector exists by \eqref{angle}, which
also gives $\ell<\infty$. Both branches in this sector lose at least
$b=-\log\cos(\theta_0/2)>0$ in log speed.
Condition on all other losses and an independent sequence of
successive marks in the sector, leaving only a Poisson count of mean
$\ell t$ random. The possible sums increase by at least $b$ per mark.
At most $1+a/b$ counts give sums in the interval. The ratio of successive
Poisson masses places a maximum at $\lfloor\ell t\rfloor$. Stirling's
bound there gives $C_\ell(1+t)^{-1/2}$, using the bound one for small $t$.
\end{proof}
\section{The Gaussian part of the profile}

The same tag acts on frequencies. Near the origin it transports the
quadratic term of the characteristic function. The nonlinear correction
is of fourth order, uniformly in time. We use the last $b$ units of time
to damp this error, and only then let $b$ grow.

\begin{lem}\label{maxlemma}
For solutions satisfying \eqref{norm}, let $T_j\to\infty$ and suppose
the fractions in \eqref{temp} tend to $p_*$. Then $F^j_{T_j}$ converges
narrowly to $\M_{p_*}$. In particular \eqref{bulk} holds uniformly.
\end{lem}
\begin{proof}
Suppress the index $j$. Write $p_t=\eta_t\{|v|\le1\}$ and put
\[
 \phi_t(\xi)=\int e^{i\xi\cdot v}F_t(dv),\qquad
 D_t(\xi)=\frac{\phi_t(\xi)-1}{|\xi|^2}\quad(\xi\ne0).
\]
Centering and the energy bound give $|D_t|\le1/2$,
$|\nabla\phi_t(\xi)|\le|\xi|$ and $\|\nabla^2\phi_t\|_\infty\le1$.
Bobylev's Fourier identity~\cite{Bob}, in integrated time form, reads
\begin{equation}\label{bob}
 \partial_t\phi_t(\xi)=\int\mathbb E_\omega
 [\phi_t(\xi_+)\phi_t(\xi_-)-\phi_t(\xi)]\,\beta(d\theta),
\end{equation}
where \eqref{tag} now acts on $\xi$. Indeed, the exponential test follows
from \eqref{averaged} by smooth spatial truncation with uniformly bounded
Hessians. For fixed $\theta$ an orthogonal involution exchanging $k$ and
$\xi/|\xi|$ carries one transverse uniform law to the other. Thus
$|u|\xi\cdot\sigma(k)$ has the law of $|\xi|u\cdot\sigma(\xi/|\xi|)$.
This factors the gain at $v'$ into the displayed product after integration
in $v,w$. Exchange gives the same answer at $w'$.

\paragraph{The linear part.}
Let $A_N$ denote \eqref{generator} restricted to $\theta\ge1/N$.
Set $\delta_N=\int_{\theta<1/N}\theta^2\,\beta(d\theta)$ and
$q_N=\int_{\theta\ge1/N}c^2s^2\,\beta(d\theta)$, with
$q=\lim_N q_N>0$. The omitted part of \eqref{bob} costs at most
$C|\xi|^2\delta_N$. Indeed $\mathbb E(\xi_+-\xi)=-s^2\xi$ and
$|\xi_+-\xi|=|\xi_-|=s|\xi|$. Expand the plus factor at $\xi$
and bound the minus factor minus one by $|\xi_-|^2/2$.
Expanding both factors around one on the retained angles gives
\[
 \partial_tD_t=A_N D_t+R_t^N,\qquad
 |R_t^N(\xi)|\le q_N|\xi|^2/4+C\delta_N.
\]
The first bound on the right comes from the product of the increments.
Since $c^4+s^4=1-2c^2s^2$, we have
$P_u^N(|\cdot|^2)(\xi)=e^{-2q_N u}|\xi|^2$.
Variation of constants therefore gives
\[
 |D_t(\xi)-P_t^ND_0(\xi)|\le |\xi|^2/8+Ct\delta_N.
\]
Here and below we can iterate the integral equation on any punctured
ball centered at zero. Neither branch leaves it. At fixed $N$ the
operator is bounded there on bounded measurable functions. The iteration
remainder tends to zero by the exponential series.

\paragraph{The quadratic term.}
For $z=rn$ with $|n|=1$, Taylor expansion gives
\[
 \left|D_0(z)+\tfrac12\int_{r|v|\le1}(n\cdot v)^2F_0(dv)\right|
 \le C\int e^{-|\log(r|v|)|}\,e_{F_0}(dv).
\]
Subtract the linear term using centering. Below the threshold use the
cubic remainder. Above it use $2+r|v|$. The energy law ignores $v=0$.
Under $P_t^N$ starting at $\xi$, the right side averages to at most
$C/\sqrt{1+t}$ for all sufficiently large $N$. Indeed the sector in
Lemma~\ref{spread} survives the cutoff. Apply its proof on each unit
interval of $\log(r|v|)$ and sum the exponential bounds.

The threshold depends on the branch choices, so we average directions
\emph{conditional} on all angles and branches. For one step with radius
ratio $a=c$ or $s$, the new direction has law
$an+\sqrt{1-a^2}\omega$. Since
$\mathbb E\omega\omega^{\mathsf T}=(I-nn^{\mathsf T})/(d-1)$,
conditional averaging multiplies $nn^{\mathsf T}-I/d$ by
$(da^2-1)/(d-1)$. Its modulus as a multiplier is at most one.
On the fixed sector both multipliers have modulus at most $\rho<1$,
even for $d=2$. The sector count is Poisson with mean $mt$, where
$m$ is its positive angular mass. Thus replacing $(n\cdot v)^2$ by
$|v|^2/d$ in the averaged integral costs at most $e^{-mt(1-\rho)}$.

Write $S_t^N$ for the truncated log speed loss. The scalar energy now
counts $S_t^N\ge\log(|\xi||v|)$. Changing this to
$S_t^N\ge\log|v|$ costs at most $C(1+|\log|\xi||)/\sqrt{1+t}$
by the same sector bound. For the limit at atoms, instead compare
$S_t^N$ directly with $S_t$ in the increasing coupling of
Lemma~\ref{sem}. Outside $\{S_t-S_t^N>1\}$ the two decisions differ
only in an interval for $S_t$ of length at most $1+|\log|\xi||$.
The exceptional probability tends to zero at fixed $t$. Hence
\begin{equation}\label{quartic}
 \left|D_t(\xi)+\frac{p_t}{2d}\right|
 \le |\xi|^2/8+\frac{C(1+|\log|\xi||)}{\sqrt{1+t}}.
\end{equation}

\paragraph{The last interval.}
Fix $b>0$. For $T>b$ and $L>0$, independent increments give
\[
 0\le p_T-p_{T-b}\le\PP(S_b>L)+C(1+L)/\sqrt{1+T-b}.
\]
Indeed, for an increment at most $L$ the earlier log speed must lie
in $[0,L]$ to cross zero. Send $T$ and then $L$ to infinity.
No mean bound on $S_b$ enters here.

Put $G(\xi)=\exp(-p_*|\xi|^2/(2d))$. It solves \eqref{bob} since
$|\xi_+|^2+|\xi_-|^2=|\xi|^2$. Write
$H_t(\xi)=|\phi_t(\xi)-G(\xi)|/|\xi|^2\le1$.
Subtract the two equations at cutoff $N$, retaining the omitted terms
as errors. The product difference is bounded by the sum of the two
factor differences. After division their weights are $c^2,s^2$.
Using the integrating factor for the finite loss rate and iterating
the positive gain yields
\[
 H_T(\xi)\le P_b^NH_{T-b}(\xi)+Cb\delta_N.
\]
At fixed $T,b$ let $N\to\infty$. The transition laws converge weakly
on the punctured space by Lemma~\ref{sem}, and $H_{T-b}$ is bounded
and continuous there. Along our sequence $p_{T_j-b}\to p_*$.
By \eqref{quartic} and Taylor expansion of $G$,
$\limsup_j H^j_{T_j-b}(z)\le C|z|^2$ for every $z\ne0$.
Reverse Fatou under the fixed probability kernel gives
\[
 \limsup_j H^j_{T_j}(\xi)\le C|\xi|^2e^{-2qb}.
\]
Send $b$ to infinity and apply the continuity theorem for characteristic
functions. The first moments have uniformly small tails, at most $1/R$
above speed $R$, so convergence also holds in $W_1$. Coupling scaled
copies of one Gaussian gives continuity of $p\mapsto\M_p$ in $W_1$.
Any sequence violating \eqref{bulk} has a subsequence with convergent
fractions, which contradicts this conclusion.
\end{proof}

\section{The energy at high speeds}

For a fast particle, replacing its partner by a particle at rest makes
a small relative error. We need this approximation after integration
over all angles. We also need both outgoing directions, since a small
change in particle mass at high speed can have a large transport cost.

\begin{lem}\label{fast}
Let $R\ge1$. Let $h$ be smooth on the cylinder, with all derivatives
bounded, and vanish for $|v|\le R$. Under \eqref{norm},
\[
 \left|\int h\,d(e_{F_T}-\eta_T)\right|
 \le C\|h\|_3 T/R.
\]
\end{lem}
\begin{proof}
Take $\|h\|_3\le1$ and set $\Psi(v)=|v|^2 h(v)$, extended by zero.
Each Cartesian derivative is $|v|^{-1}$ times a linear combination of
cylinder derivatives with smooth angular coefficients. Thus
$\|\nabla^2\Psi\|_\infty\le C$ and $\|\nabla^3\Psi\|_\infty\le C/R$.
Write $K(v,w)=\int\mathbb E_\omega\Delta\Psi\,\beta(d\theta)$.
By symmetry take $r=|v|\ge b=|w|$. We claim that
\begin{equation}\label{pair}
 |K(v,w)-K(v,0)-K(w,0)|\le Cr^2 b/R.
\end{equation}
For $r\le R/2$ every output speed is below $R$ by energy conservation.
Otherwise compare $z=v'-v$ with the displacement $z_0$ for $(v,0)$.
When $v\ne w$, rotate the transverse vector for $z_0$ by a shortest
rotation from $v/r$ to $(v-w)/|v-w|$. The operator norm of its difference
from the identity equals the chord length between the axes. Inserting
$(v-w)/r$ bounds this length by $2b/r$. The collision formula gives
\[
 |z|+|z_0|\le C\theta r,\quad |z-z_0|\le C\theta b,\quad
 |\mathbb E(z-z_0)|\le C\theta^2 b.
\]
These bounds also hold with $z=0$ when $v=w$.

In the averaged linear term
$(\nabla\Psi(v)-\nabla\Psi(w))\cdot\mathbb E z$, replacing $w$ by
zero costs at most $C\theta^2rb$ since $\mathbb E z=-s^2(v-w)$.
In the integral Taylor remainder the two displacement factors contract
against the sum of Hessians at $v+tz,w-tz$, for $0\le t\le1$.
Replacing the factors costs at most $C\theta^2rb$. Each Hessian argument
moves by at most $Cb$, so replacing the Hessians costs at most
$C\theta^2 r^2 b/R$. Finally \eqref{averaged} bounds the averaged
increment for $(w,0)$ by $C\theta^2 b^2$. Integrate and use $r>R/2$
to obtain \eqref{pair}.

Now $K(v,0)=|v|^2Ah(v)$ for $v\ne0$, and $K(0,0)=0$.
The two subtractions in \eqref{pair} thus account for exactly one copy
of the tag generator in \eqref{weak}. The remaining error per unit time
is at most $C/R$, since $\int |w|F_t(dw)\le1$ and the energy is one.
Use $h_t=P_{T-t}h$ in place of $h$. Speeds never increase, so the same
vanishing condition holds. Lemma~\ref{sem} preserves the derivative
bounds and gives $\partial_t h_t=-Ah_t$, cancelling the generator.

To justify this test, first multiply $|v|^2h_t$ by a smooth ball cutoff
at scale $L$. On this fixed support the test is continuously differentiable
in time in the spatial $C^2$ norm by Lemma~\ref{sem}. Telescope over
a time partition, freezing the test on each interval for \eqref{weak}.
The error in the collision term tends to zero by \eqref{averaged}.
Narrow continuity gives the integral of the time derivative in the other
term. The cutoff tests have uniformly bounded Hessians by the product rule,
and their time derivatives are bounded by $C|v|^2$. Thus dominated
convergence removes the cutoff. The initial term is
$\int P_T h\,de_{F_0}=\int h\,d\eta_T$, proving the estimate.
\end{proof}

\subsection{From energy to particle mass}
We separate the transport argument from the dynamics. Fix a smooth
$0\le\chi\le1$ on $[0,\infty)$, zero through one and one from two
onwards. Write $\chi_R(v)=\chi(|v|/R)$.

\begin{lem}\label{match}
Suppose probability laws $U_j,V_j$ converge narrowly to the same law
of second moment $a$. Both second moments tend to one. For some
$R_j\to\infty$, suppose $\int\chi_{R_j}\,de_{V_j}\to1-a$ and
\[
 \sup_{\|h\|_6\le1}
 \left|\int \chi_{R_j}h\,d(e_{U_j}-e_{V_j})\right|\to0,
\]
where the tests are smooth with all cylinder derivatives bounded.
Then $W_2(U_j,V_j)\to0$.
\end{lem}
\begin{proof}
Fix $0<\delta<1$. In the coordinates $(\log|v|,v/|v|)$ take a smooth
partition of unity $q_i$ with supports of Euclidean diameter at most
$\delta$. For example, translate a bump supported in $(-1,1)^{d+1}$
and positive on $[-1/2,1/2]^{d+1}$ over the integer grid. Divide by
the sum, which has positive minimum by periodicity. Rescale to mesh
$\delta/(2\sqrt{d+1})$ and restrict to the cylinder. Bounded overlap
gives uniform derivative bounds for every signed sum at fixed mesh.

Suppress $j$. Let $a_i,b_i$ be the masses of $q_i\chi_R e_U$ and
$q_i\chi_R e_V$. Testing with $\sum_i\operatorname{sign}(a_i-b_i)q_i$
gives $\sum_i|a_i-b_i|=o(1)$. In each cell take the product of the two
normalized measures with weight $\min(a_i,b_i)$, skipping zero weights.
Their sum $\pi$ pairs energy of total mass $1-a+o(1)$.

To pair particles use instead
\[
 d\gamma(v,w)=\frac{d\pi(v,w)}{\max(|v|,|w|)^2}.
\]
Its marginals lie below $U,V$, and its mass is at most $R^{-2}\int d\pi$.
Within a cell the smaller speed is at least $e^{-\delta}$ times the
larger, and directions differ by at most $\delta$. Thus
\[
 \int |v-w|^2\,d\gamma\le(1-e^{-\delta}+\delta)^2\int d\pi.
\]
Each marginal has second moment between $e^{-2\delta}\int d\pi$ and
$\int d\pi$. Choose $\delta\downarrow0$ along the sequence, moving to
mesh parameter $1/n$ only once the discrepancy sum stays below $1/n$.
The cost tends to zero, and each marginal removes energy tending to $1-a$.

The two remainders have equal mass tending to one. After normalization
they retain the narrow limit and their second moments tend to $a$.
For clarity, subtract the integrals of $\min(|v|^2,L)$ from these
moments. Twice the difference bounds the energy above speed $\sqrt{2L}$,
so the tails are uniformly small as $L\to\infty$. Partition a large box
into finitely many small cells with limit-null boundaries, avoiding atoms
of the coordinate projections. Couple common masses within cells by
products. The cost is at most the squared maximum cell diameter.
Couple leftovers by a normalized product if any remain. The cost is at
most twice the sum of their second moments. Outside the box this is small,
and inside it tends to zero by convergence of each cell mass. Taking
arbitrarily large boxes and small cells proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{prof}]
Along any sequence $T\to\infty$ pass to a subsequence with $p\to p_*$.
Take $R=T^2$. Conditioning on the starting speed in Lemma~\ref{spread}
gives $\eta_T\{1<|v|\le2R\}=o(1)$. Hence $\alpha=\PP(Z\ne0)=o(1)$,
since above $2R$ the mass in \eqref{proxy} is at most $(2R)^{-2}$.
Use $Y=Z$ when $Z\ne0$ and $Y=X$ otherwise. Then
\[
 \mathbb E|Y-X-Z|^2=p\alpha,\qquad
 \operatorname{Law}(Y)=(1-\alpha)\M_p+\nu_T.
\]
Both $F_T$ and this law tend narrowly to $\M_{p_*}$ by
Lemma~\ref{maxlemma} and $\alpha\to0$. Their second moments tend to one.
On the support of $\chi_R$, the energy of $\nu_T$ equals the tag measure.
Its selected mass tends to $1-p_*$. The selected Gaussian energy tends
to zero by the uniform fourth moment bound. Lemma~\ref{fast} applied to
$\chi_R h$ gives the comparison in Lemma~\ref{match}, since multiplication
by $\chi_R$ costs a bounded factor in cylinder norm and $T/R\to0$.
This proves \eqref{main} by the triangle inequality.

Finally take $B\sim\M_1$. In any coupling of $X+Z$ with $B$, recover
$(X,Z)$ by its conditional law given the sum. Then
\[
 \mathbb E[(X+Z)\cdot B]\le\sqrt p+
 (\mathbb E|B|^4)^{1/4}\alpha^{1/4}
\]
by Cauchy--Schwarz twice and $\mathbb E|Z|^2\le1$.
Conversely, take $X=\sqrt p B$ and $Z$ independent of $B$ to attain
correlation $\sqrt p$. Both laws have energy one, so expanding the
squared distance and using \eqref{main} gives \eqref{cost}. The
subsequence argument gives uniformity, as in Lemma~\ref{maxlemma}.
\end{proof}

\section{Collision rates that depend on relative speed}

We now multiply the collision rate in \eqref{weak} by $|u|^\gamma$.
The Fourier factorization no longer applies. We use entropy to identify
the gas at bounded speeds. For soft potentials a second issue arises.
The time for speed $r$ to decrease by a fixed factor grows like
$r^{-\gamma}$. We must account for energy between bounded speeds and
the scale $T^{-1/\gamma}$.

\subsection{Entropy solutions}
Keep \eqref{angle} and assume
\begin{equation}\label{angular}
 \beta(d\theta)\ge b_0\theta^{-1-\nu}d\theta
 \quad(0<\theta<\theta_0),\qquad b_0>0,\quad 0<\nu<2
\end{equation}
for some $0<\theta_0\le\pi/2$. Take either $-4<\gamma\le0$, or
$0<\gamma<2$ with $\int\theta^{2-\gamma}\,\beta(d\theta)<\infty$.
From now on entropy solutions satisfy \eqref{norm} at every time.
We use the same symbol for a law and its density when convenient.
Set $a=f(v)f(w)$, $a'=f(v')f(w')$ and
$d\Lambda=dv\,dw\,\beta(d\theta)\,d\omega$ with normalized transverse
measure. Write
\begin{align*}
 H(f)&=\int f\log f\,dv,\qquad \mathcal H(f)=H(f)-H(\M_1),\\
 D(f)&=\tfrac14\int |u|^\gamma(a'-a)\log(a'/a)\,d\Lambda.
\end{align*}
Use zero at $a=a'=0$ and infinity if exactly one product vanishes.
By \eqref{norm}, $\mathcal H$ is relative entropy with respect to $\M_1$.

\begin{defn}
An entropy solution is a normalized narrowly continuous solution with densities
$f_t$ of finite entropy at every time. For compact smooth tests it satisfies
\[
 \int\psi\,d(F_t-F_b)=\frac12\int_b^t\iint |u|^\gamma F_s(dv)F_s(dw)
 \int\mathbb E_\omega\Delta\psi\,\beta(d\theta)\,ds
\]
on every subinterval $[b,t]$, with the convention below. For $\gamma<-2$
at the initial endpoint, interpret the time integral as an improper
integral. The identity at interior starts and narrow continuity give
its limit for each compact smooth test.
For almost every starting time $b$ and every later $t$,
\begin{equation}\label{ent}
 \mathcal H(f_t)+\int_b^t D(f_s)\,ds\le\mathcal H(f_b).
\end{equation}
For $\gamma<-2$ use the following collision integral on $|u|<1$:
\begin{equation}\label{sym}
 \tfrac14\int_{|u|<1}|u|^\gamma(a-a')\Delta\psi\,d\Lambda.
\end{equation}
\end{defn}
On each annulus $0<\varepsilon<|u|<1$, \eqref{sym} agrees with the
angularly averaged formula when $D(f)<\infty$. At fixed center and relative
speed, exchanging $k$ and $\sigma$ preserves the measure and reverses
$\Delta\psi$. Average the two expressions with an angular cutoff,
then remove the cutoff.
For \eqref{sym}, the pointwise bound
$|\Delta\psi|\le C\|\nabla^2\psi\|_\infty\theta |u|^2$ follows by
integrating the difference of gradients along the displacements.
Since $(a-a')^2/(a+a')\le (a'-a)\log(a'/a)$, Cauchy--Schwarz bounds
\eqref{sym} by $C\|\nabla^2\psi\|_\infty\sqrt{D(f)}$.
Here $|u|^{4+\gamma}\le1$ and exchange treats the $a'$ term.
We use dissipation on interior intervals first. Narrow continuity and
constant second moment give continuity against continuous tests of at
most quadratic growth, by the truncation argument in Lemma~\ref{match}.

\subsection{A clock for soft potentials}
Put $g=-\gamma>0$. Use the choices \eqref{tag} at rate
$r^{-g}\beta(d\theta)$, with zero absorbing. The tag now reaches zero
in finite time. This is the time change for a tagged fragment in
self-similar fragmentation \cite{Ber}. The following construction also
controls derivatives of the transition operators needed for the weak
equation.

\begin{lem}\label{clock}
The angular truncations define in the limit a probability semigroup
$Q_t$ with generator $Lh(v)=|v|^{-g}Ah(v)$ off zero. For smooth
cylinder tests with bounded derivatives of all orders vanishing on
$|v|\le a$, $a>0$, the same vanishing holds for $Q_t h$ and
\[
 \partial_t Q_t h=LQ_t h=Q_t Lh,\qquad
 \|Q_t h\|_m\le C_{a,m,B}\|h\|_{2m}\quad(0\le t\le B).
\]
From speed $r>0$ its speed at time $t$ has law $r e^{-S_\tau}$,
where $\tau$ solves
\[
 t=r^g\int_0^\tau e^{-gS_s}\,ds.
\]
Use speed zero at and after $r^g I_g$, where
$I_g=\int_0^\infty e^{-gS_s}\,ds$ is finite, positive and atomless.
\end{lem}
\begin{proof}
For $\theta\ge1/N$ run the jump chain until the speed falls below
a positive cutoff. Above it the rates are bounded. As the cutoff
decreases these paths agree until they cross it. Any accumulation of
jump times at finite time must therefore have limiting speed zero.
Extend the path by zero there. Denote its semigroup by $Q_t^N$ and its
generator on the stated tests by $L_N=r^{-g}A_N$.

On functions vanishing through speed $a$, the generator is bounded in
each derivative norm at fixed $N$. Indeed rotations and log translations
commute with $A_N$, and $r^{-g}$ and its cylinder derivatives are bounded
on $r\ge a$. The exponential series gives the stopped evolution on these
tests. Uniformly in $N$ the estimate after \eqref{generator} gives
$\|L_N h\|_m\le C_{a,m}\|h\|_{m+2}$. To control the evolution itself,
scale every holding time by the same factor:
\[
 (Q_t^N h)(e^b v)= Q_{t e^{-gb}}^N[h(e^b\,\cdot)](v).
\]
Differentiate in $b$ at zero, using cutoff $a/2$ for small $b$.
Each derivative acts on the input or introduces a time derivative and
a factor from $te^{-gb}$. Thus $k$ derivatives give a linear combination
of $t^j Q_t^N L_N^j\partial_y^i h$ with $i+j\le k$.
Rotations commute with the evolution. Supremum norm contraction now
gives the stated bound since $i+2j\le2k$.

For $M>N$, integrate the derivative of $Q_{t-s}^M Q_s^N h$ in $s$.
The generator difference satisfies
$\|(L_M-L_N)f\|_m\le C_{a,m}\delta_N\|f\|_{m+2}$.
The evolution bounds thus give convergence in every derivative norm
uniformly on bounded time intervals. Both generator identities follow
by integration and passage to the limit. At each starting point the
transition measures stay in the closed ball of its speed. Our tests
and constants approximate continuous functions there uniformly, by
subtracting the value at zero before cutting off near zero and smoothing.
This proves weak convergence to a probability kernel. Uniform convergence
on tests gives its semigroup law.

The holding times at speed $x$ equal the Maxwell holding times multiplied
by $x^g$. Thus the clock formula holds for $S^N$. In the coupling of
Lemma~\ref{sem}, $S^N\to S$ uniformly on compact time intervals since
the omitted sum increases with time and tends to zero at each endpoint.
The clocks converge uniformly there too. Before extinction their inverses
converge by strict increase. Almost surely $S$ has no jump at the inverse
of a fixed $t$. Indeed, jumps larger than $\epsilon$ have finite rate.
If this rate is positive, condition on the smaller jumps (including
size $\epsilon$) and on the times and sizes of the first $n-1$ larger
jumps. Until the next larger jump the clock follows a known strictly
increasing curve. Its value at that jump equals $t$ for at most one
waiting time, which has probability zero under the exponential law.
Take the union over $n$ and $\epsilon=1/j$ for positive integers $j$.
At or after extinction the
inverses diverge and the speeds tend to zero, since a fixed sector gives
$S_s\to\infty$ almost surely.

Equation \eqref{lap} gives $\mathbb E I_g=1/\lambda(g)$.
Retain a band of positive jump sizes of finite positive intensity.
Condition on the independent remainder, the band sizes and all band
times except the first. The first time is uniform between zero and
the second. Moving it later strictly increases the integral on the
intervening interval without changing it elsewhere. This proves
atomlessness.
\end{proof}

Include $\infty$ as a fixed point on the compact speed interval
$[0,\infty]$. Up to halving, the inverse clock runs at rate at most
$(2/r)^g$. The probability of halving by time $t$ is therefore at most
\[
 \PP(S_{t(2/r)^g}\ge\log 2)\le 2(1-e^{-t(2/r)^g\lambda(1)}).
\]
This gives continuity at infinity. Monotonicity gives continuity at
zero. At finite positive speeds, scaling and the absence of jumps at a
fixed physical time give joint weak continuity in starting speed and
time. For $t>0$ even the probability of absorption
$\PP(r^g I_g\le t)$ is jointly continuous by atomlessness, with endpoint
values one and zero. Hence if initial speed laws converge narrowly to
$\rho$ and $t_j\to t>0$, the evolved laws converge to $\rho Q_t$ and
their atoms at zero converge to
\begin{equation}\label{atom}
 p_\rho(t)=\int\PP(r^g I_g\le t)\,\rho(dr).
\end{equation}
Here $Q_t$ also denotes the radial transition. Both conclusions follow
by uniform continuity on compact sets of speeds and positive times.

\subsection{The profile for entropy solutions}
For $\gamma<0$ take $\eta_T=e_{F_0}Q_T$ and
\[
 p=\eta_T(\{0\})=\int\PP(|v|^g I_g\le T)\,e_{F_0}(dv).
\]
Use \eqref{proxy} with this $p$. The threshold one still converts energy
to a probability law. It no longer defines the thermal fraction.
For $\gamma=0$ retain \eqref{temp} and \eqref{proxy}.
For $\gamma>0$ take $p=1$ and $Z=0$.

\begin{thm}\label{entropyprofile}
For fixed dimension, exponent and angular measure as above,
\eqref{main}--\eqref{cost} hold uniformly over entropy solutions
on $[0,T]$. For each fixed $p_0>0$, uniformly when $p\ge p_0$,
\begin{equation}\label{strong}
 \|f_T-\M_p\|_1+|H(f_T)-H(\M_p)|=o(1).
\end{equation}
Every ancient entropy solution equals $\M_1$.
\end{thm}

Sections 7--11 treat the soft case and Section 12 treats the hard case.
The ancient assertion follows from \eqref{bulk} alone. At a fixed
endpoint take intervals of increasing length ending there. Along a
subsequence $p$ converges, so the endpoint law is Gaussian with energy
equal to that limit. Its energy is one by hypothesis.

\section{The error in replacing the slower particle by one at rest}
For soft potentials the error in Lemma~\ref{fast} must be small even
after integration over times of order $R^g$. Pairs with almost equal
velocities require special care. Their collision rate can be arbitrarily
large. We use entropy dissipation only on a region where exchanging
incoming and outgoing velocities preserves the restriction on the pair.

Put $m_R(x)=\min(1,(x/R)^8)$ for $R\ge2$. Take smooth cylinder tests
$h$ whose derivatives through order three, including $h$, are bounded
by $m_1(|v|)$. Write $h_R(v)=h(v/R)$ and
$Y_h(R,t)=\int h_R\,de_{F_t}$.

\begin{lem}\label{linear}
For $0<g<4$ and $\epsilon=(4-g)/4$,
\begin{equation}\label{err}
 \left|\partial_tY_h(R,t)-\int Lh_R\,de_{F_t}\right|
 \le C R^{-g-\epsilon}
 +C R^{-(g+\epsilon)/2}\sqrt{D(f_t)}.
\end{equation}
The estimate holds in integrated form on intervals of finite total
dissipation. For tests continuously differentiable in time in the
weighted test norm, subtract $Y_{\partial_t h}$ inside the modulus.
\end{lem}
\begin{proof}
Set $\Psi(v)=|v|^2h_R(v)$ and $l=(|v|^2+|w|^2)^{1/2}$.
On the ball of radius $2l$ the Hessian is bounded by $C m_R(l)$,
by the Cartesian derivative formula in Lemma~\ref{fast}.
The same Taylor expansion as there gives
\begin{equation}\label{increment}
 |\Delta\Psi|\le C m_R(l)|u|^2\theta,\qquad
 |\mathbb E_\omega\Delta\Psi|\le C m_R(l)|u|^2\theta^2.
\end{equation}
Write $K_g(v,w)=|u|^{-g}\int\mathbb E_\omega\Delta\Psi\,\beta(d\theta)$
off the diagonal. Then $K_g(v,0)=|v|^2Lh_R(v)$. We estimate half the
pair integral of
\[
 K_g(v,w)-K_g(v,0)-K_g(w,0),
\]
using \eqref{sym} for the first term near the diagonal. By symmetry
write $r=|v|\ge b=|w|$ in the bounds.

\paragraph{Separated speeds.}
For $b\le r/2$ we have
\[
 |K_g(v,w)-K_g(v,0)|\le C r^{2-g}
 \begin{cases}
 m_R(r)b/r,&r\le R,\\
 b/R,&r>R.
 \end{cases}
\]
Indeed the rotation coupling in Lemma~\ref{fast} changes the linear
term and the displacement factors by at most $C\theta^2rb m_R(r)$
before the rate factor. For the Hessian arguments the cost is
$C\theta^2r^2 b$ times the third derivative bound on the ball of radius
$2r$. This bound is $C m_R(r)/r$ for $r\le R$ and $C/R$ otherwise.
Finally $||u|^{-g}-r^{-g}|\le C r^{-g}b/r$ by $|u|\ge r/2$.
Both cases give at most $Cr^2 b R^{-g-1}$, integrable at that rate.

The subtraction at $w$ costs at most $Cb^{2-g}m_R(b)$ times the
probability of a partner of speed at least $b$. This probability is
at most $\min(1,b^{-2})$, so the product is at most $Cb^2 R^{-g-2}$.
The same estimate with a constant factor handles the subtraction at
$v$ when $b>r/2$, since the partner then has speed at least $r/2$.

\paragraph{Comparable speeds.}
Set $\alpha=1/4$ and
\[
 U=\{|u|\le (l/8)\min(1,l^{-\alpha})\}.
\]
Both $l$ and $|u|$ are collision invariants of the pair. On $U$ both
speeds exceed $l/2$ for $l>0$, since their difference is at most $l/8$
and the larger is at least $l/\sqrt2$. In particular $U$ lies in the
comparable region. On each shell $J\le l<2J$ there, the pair mass is
at most $C\min(1,J^{-4})$ by the two energy bounds. This mass bound
holds throughout $b>r/2$ as each speed is at least $l/\sqrt5$.

Outside $U$ with $l\ge1$, \eqref{increment} gives
$|K_g|\le C m_R(l)l^{2-g+\alpha(g-2)_+}$.
Summing over $J=1,2,4,\ldots$ costs at most $CR^{-g-1}$ since
$1<2-\alpha(g-2)_+$ and $g+2-\alpha(g-2)_+<8$.
For $l<1$ the bound $Cm_R(l)l^{2-g}$ costs at most $CR^{-8}$.

On $U$ apply \eqref{sym} and Cauchy--Schwarz as in the entropy
definition. Exchange removes the term with $a'$ after squaring
\eqref{increment}. The result is bounded by
\[
 C\sqrt{D(f_t)}\left(\iint_U m_R(l)^2|u|^{4-g}
 \,F_t(dv)F_t(dw)\right)^{1/2}.
\]
Below $l=1$ the integral costs at most $R^{-16}$. Above one it costs
at most
\[
 C\sum_{J=1,2,4,\ldots}m_R(J)^2 J^{-g-\alpha(4-g)}
 \le CR^{-g-\epsilon},
\]
by splitting the geometric sums at $R$. This proves \eqref{err}.

\paragraph{Passage to the weak equation.}
First restrict to bounded relative speed annuli and angles away from
zero. Exchange is exact on $U$ and its complement. On $|u|<1$ the
signed form converges by the bound following \eqref{sym}. On $|u|\ge1$
the angular average is dominated by $C(1+l^2)$. Thus one can switch
forms across the boundary of $U$ by the preceding integrable estimates.
Smooth outer cutoffs of $\Psi$ preserve the derivative bounds up to a
constant. At zero $\Psi$ extends as a $C^3$ function since its derivatives
of order $j\le3$ are $O(|v|^{10-j})$. Compact $C^3$ tests follow by
smoothing in $C^2$, using the same signed and averaged estimates.
The bounds are integrable in time by \eqref{ent} on interior intervals.
Dominated convergence thus removes the outer cutoff. Time partitions
as in Lemma~\ref{fast} give the asserted time derivative term.
\end{proof}

\section{Entropy from energy in a ball}
We need an entropy estimate that does not depend on the initial entropy.
Guillen and Silvestre~\cite{GS} proved monotonicity of Fisher information
for a class of Landau interactions. Imbert, Silvestre and Villani~\cite{ISV}
proved it for a class of Boltzmann kernels. Monotonicity alone gives
no uniform bound here, since we do not bound the initial Fisher information.

Our argument uses angular cancellation as in \cite{ADVW}. See also
\cite{CS} for weighted integrability estimates. We keep track of the
radius of a ball that contains a given amount of energy.

\begin{lem}\label{coerce}
Under \eqref{angular} and \eqref{norm}, suppose
\[
 \int_{|w|\le R}|w|^2 f(w)\,dw\ge b,\qquad 0<b\le1,\quad R\ge4/b.
\]
For constants $C,A,\alpha>0$ depending only on the dimension and kernel,
\begin{align}
 \int_{f>K} f\,dv&\le C(R/b)^A(1+D(f))K^{-\alpha},\qquad K\ge1,
 \label{densitytail}\\
 \mathcal H(f)&\le C\log(CR/b)+C\log(1+D(f)).\label{Hbound}
\end{align}
For fixed $R,b$ and bounded dissipation these densities are relatively
compact in $L^1$. Their entropies converge under $L^1$ convergence.
\end{lem}
\begin{proof}
Put $q=\sqrt f$, $G=\max(0,-\gamma)$ and
$W(x)=x^2(1+x^2)^{-1-G/2}$. Then $W(x)\le x^\gamma$ and
$|xW'(x)|\le C W(x)$. Write $W=W(|v-w|)$ in pair integrals.

\paragraph{Two small turns.}
Sample the half-angle from a smooth probability density supported in
$(\delta,2\delta)$ or $(3\delta,4\delta)$ by scaling a fixed bump.
For either choice and $8\delta<\theta_0$, we have
\begin{equation}\label{one}
 \iint f(w)W\mathbb E(q(v')-q(v))^2\,dv\,dw
 \le C(\delta^\nu D(f)+\delta^2).
\end{equation}
Indeed the integral of $W\mathbb E(q(v')q(w')-q(v)q(w))^2$ is at most
$C\delta^\nu D(f)$ by \eqref{angular} and
$(x-y)\log(x/y)\ge4(\sqrt x-\sqrt y)^2$.
Expand both squares. In the product cross term use
$2q(w)q(w')\le f(w)+f(w')$ and exchange incoming and outgoing pairs.
The left side of \eqref{one} exceeds the product integral by at most
the integral of $f(w)W\mathbb E(f(v')-f(v))$.
At fixed $w$ and half-angle $a$, the radius about $w$ shrinks by
$\cos a$ and uniform directions remain uniform. Thus the difference
uses the weight $(\cos a)^{-d}W(x/\cos a)-W(x)$ against $f(v)f(w)$,
where $x=|v-w|$. The derivative bound gives $O(\delta^2)$ uniformly.

Apply the turns successively about the same $w$, smaller interval first.
The squared triangle inequality gives \eqref{one} for the final point
$z$ in place of $v'$. For the second step the first radial substitution
changes the weight by at most a constant factor. We can restrict paths
with bounded relative density since the squared difference is nonnegative.
We do so to obtain a continuous transition density off $v=w$ with
\begin{equation}\label{smooth}
 K_\delta(v,w;z)\le C\delta^{-d-1}|v-w|^{-d}.
\end{equation}

In units of the initial radius, the final radius is $s=\cos a\cos a'$
for successive half-angles $a,a'$. In the plane retain turns of the
same sign. The unsigned turn is $a+a'$ and the absolute Jacobian to
$(s,a+a')$ is $\sin(a'-a)\ge c\delta$ for small $\delta$.
The sum and $2s-\cos(a+a')=\cos(a'-a)$ recover the ordered angles.
The two densities cost $C\delta^{-2}$ and $s$ stays away from zero.

In higher dimensions the cosine of the total turn is
$z_0=s+\sin a\sin a'\,u_0$, where $u_0$ is one coordinate of a
uniform point on $\mathbb S^{d-2}$. Reweight by a smooth nonnegative
bump inside $(-1/2,1/2)$ and normalize. Its density is now bounded.
At fixed $a'$ the map $(a,u_0)\mapsto(s,z_0)$ is injective with
absolute Jacobian $\sin^2 a\cos a'\sin a'\ge c\delta^3$.
The remaining direction is uniform by rotation invariance.
Since $1-z_0^2$ is comparable to $\delta^2$, division by the spherical
cosine density costs $C\delta^{3-d}$. The density of $a$ costs
$C/\delta$. Integrating over $a'$ gives \eqref{smooth} after dilation.
The compact smooth supports give continuity across the boundaries.

\paragraph{Large values of the density.}
Write $M(v)=\int W f(w)\,dw$ and $\langle v\rangle=(1+|v|^2)^{1/2}$.
Then
\[
 M(v)\ge c b R^{-2-G}\langle v\rangle^{-G}.
\]
Indeed the integral of $|v-w|^2 f(w)$ over the partner ball is at
least $b-1/(R^2-1)$ by minimizing in $v$. Its mass is at least
$1-R^{-2}$ and its first moment vector has norm at most $1/R$ by
centering. For $|v|\le2R$ use $|v-w|\le3R$ there. Otherwise the
distance is between $|v|/2$ and $3|v|/2$.

On $E=\{f>K\}$ integrate $q(v)^2\le2(q(v)-q(z))^2+2q(z)^2$
against $W f(w)K_\delta(v,w;z)$. The difference uses \eqref{one}.
For $|v-w|<\eta$ the second term costs $C\eta^2$ by $W\le\eta^2$
and the two radial substitutions, dropping the restriction to $E$.
Elsewhere use \eqref{smooth}, $|E|\le1/K$ and $\int q^2=1$. Hence
\[
 \int_E Mf\le C(\delta^\nu D(f)+\delta^2+\eta^2+
 \delta^{-d-1}\eta^{-d}/K).
\]
Take $\delta=cK^{-1/(4d+4)}$ with small fixed $c$ and
$\eta=K^{-1/(4d)}$. Interpolate the resulting weighted mass with
$\int\langle v\rangle^2 f=2$ by H\"older, using power $2/(2+G)$
on the weighted mass. This gives \eqref{densitytail} with
$\alpha=2\nu/((4d+4)(2+G))$. Integrating the smaller of one and
\eqref{densitytail} at $K=e^s$ over $s>0$ proves \eqref{Hbound}.

\paragraph{Compactness.}
On a fixed ball approximate $q$ by
\[
 M(v)^{-1}\iint W f(w)K_\delta(v,w;z)q(z)\,dw\,dz.
\]
Jensen's inequality, the lower bound on $M$ and \eqref{one} give
uniformly small $L^2$ error as $\delta\downarrow0$. At fixed $\delta$
discard $|v-w|<\eta$ and $|w|>L$ with smooth cutoffs. The squared
$L^2$ cost is at most $C(\eta^2+L^{-2})$ by Cauchy--Schwarz.
Indeed the discarded weight at each $v$ has this bound. The integral
with $q(z)^2$ is bounded by the radial substitutions. The remaining
kernel is uniformly continuous on a compact set since
$|z-w|\le|v-w|$. Its modulus in $v$ integrates uniformly against
$f(w)q(z)$ by Cauchy--Schwarz on the bounded $z$ set. The denominators
are uniformly Lipschitz since $W'$ is bounded. Arzel\`a--Ascoli gives
local $L^2$ compactness. Energy controls the $L^2$ tails of $q$, so
the squares are relatively compact in $L^1$.

The positive entropy above $K$ tends uniformly to zero by
\eqref{densitytail}, including the boundary term $\log K\int_E f$.
The negative part is bounded by $|v|f+e^{-1-|v|}$, with uniformly small
tails by energy. Bounded density truncations on balls now give entropy
convergence by dominated convergence along almost everywhere convergent
subsequences.
\end{proof}

\begin{lem}[Entropy at the observation time]\label{observe}
Let $f$ be an entropy solution on $[0,t]$ with $t>0$ and $-4<\gamma\le0$.
If $f_t$ satisfies the ball condition of Lemma~\ref{coerce}, then
\[
 \mathcal H(f_t)\le C\log\frac{CR}{b\min(1,t)}.
\]
\end{lem}
\begin{proof}
Write $B(s)=\int |v|^2(1-\chi_R(v))f_s(v)\,dv$.
The test has uniformly bounded Hessian. The averaged estimate for
$|u|\ge1$ costs at most $C|u|^2$ after weighting. Below one it costs
at most $C$ if $\gamma\ge-2$. Otherwise use \eqref{sym}. Thus $B$ is
continuous and locally absolutely continuous away from zero, with
$|B'|\le C(1+\sqrt{D})$, writing $D=D(f_s)$.

Take the last interval $[a,t]$ where $B\ge b/2$. Since $B(t)\ge b$,
it has positive length. Apply \eqref{Hbound} at radius $2R$ with
threshold $b/2$. With $H_s=\mathcal H(f_s)$, for almost every $s$ there,
\[
 1+D\ge c(b/R)^A e^{\lambda H_s},\qquad
 H_s\ge H_t+\int_s^t D(f_u)\,du
\]
for some $\lambda>0$. If $c(b/R)^A e^{\lambda H_t}<2$ we are done.
Otherwise $D\ge1$ and $D\ge c(b/R)^A e^{\lambda H_s}/2$.
For $\mu>0$, integrate the derivative of
$\exp(-\mu\int_s^t D(f_u)\,du)$ first away from $a$ to get
\[
 \int_a^t e^{-\mu H_s}D(f_s)\,ds\le e^{-\mu H_t}/\mu.
\]
Taking $\mu=\lambda$ bounds $t-a$ by $C(R/b)^A e^{-\lambda H_t}$.
Taking $\mu=\lambda/2$ bounds the variation of $B$ by
$C(R/b)^{A/2}e^{-\lambda H_t/2}$ since $1+\sqrt D\le2\sqrt D$.
If $a>0$ this variation is at least $b/2$. Otherwise the duration is
$t$. Either bound gives the claim without an entropy inequality at $a$.
\end{proof}

\begin{lem}\label{zerod}
Under the hypotheses of Lemma~\ref{coerce} with fixed $R,b$, every
sequence with $D(f_j)\to0$ has a subsequence converging in $L^1$ and
in entropy to $\M_a$ for some $0<a\le1$.
\end{lem}
\begin{proof}
Extract an $L^1$ and almost everywhere limit $f$. It has mass one,
mean zero by the first moment tail bound, and energy $a\le1$ by Fatou.
A density cannot have zero energy. Exchange on each finite angular band
gives almost everywhere convergence also at the outgoing velocities.
Fatou gives $D(f)=0$. Thus for almost every center $x$ and radius $r$,
\[
 k\mapsto f(x+rk)f(x-rk)
\]
has equal values at almost every pair of directions less than $\theta_0$
apart, by \eqref{angular}. On each cap of diameter below $\theta_0$
this function is constant almost everywhere by Fubini. Overlapping open
caps give one constant on the connected sphere.

Consequently the joint law of the sum and difference of two independent
draws is invariant under rotations of the difference alone. Taking its
Fourier transform shows that $\phi(x+y)\phi(x-y)$ depends on $y$ only
through $|y|$, where $\phi$ is the characteristic function of $f$.
Near zero take the $C^2$ logarithm with value zero at zero. Differentiating
the radial sum of logarithms twice in $y$ at zero shows that the Hessian
of $\log\phi(x)$ is scalar. On a small cube each first partial derivative
depends only on its own coordinate. Equality of the diagonal second
derivatives for independent coordinates makes them constant, since
$d\ge2$. The mean and energy give $\phi(x)=\exp(-a|x|^2/(2d))$ there.
For arbitrary $\xi$, take $x=\xi/2$ and rotate $y=x$ to a perpendicular
vector. This expresses $\phi(\xi)$ as a product at two frequencies of
length $|\xi|/\sqrt2$. Iteration proves the formula everywhere.
Entropy convergence follows from Lemma~\ref{coerce}.
\end{proof}

\section{Soft potentials at speed $T^{1/g}$}
The dissipation term in \eqref{err} poses a problem at early times.
There is no uniform bound on the initial entropy. Instead we follow
each speed band only while its contribution exceeds a small threshold.
Then some energy lies in a known ball and Lemma~\ref{observe} applies.

\begin{lem}\label{fastsoft}
Fix $a>0$, $0<g<4$ and put $R=T^{1/g}$. Uniformly over entropy
solutions and smooth cylinder tests with bounded derivatives of all
orders, $\|h\|_6\le1$ and $h=0$ through speed $a$,
\[
 \int h(v/R)\,(e_{F_T}-\eta_T)(dv)=o(1).
\]
\end{lem}
\begin{proof}
Take $\chi$ nondecreasing in the definition of $\chi_R$.
Set $U_j=aR2^{j-1}$ for $j\ge0$ and take $T$ large so $U_0\ge2$.
Define
\[
 \begin{aligned}
 h_j(x)&=h(U_j x/R)\big[\chi(|x|)-\chi(|x|/2)\big],\\
 B_j(s)&=\int (Q_{(T-s)/U_j^g}h_j)(v/U_j)\,e_{F_s}(dv).
 \end{aligned}
\]
The terminal tests telescope to $h(v/R)$ and their absolute values
sum to $|h(v/R)|$. Each $h_j$ lives at speeds between one and four.
Since $T/U_j^g\le(2/a)^g$, Lemma~\ref{clock} bounds the first three
derivatives of the propagated tests uniformly. Dilation gives
$L[f(\cdot/U_j)](v)=U_j^{-g}(Lf)(v/U_j)$.
The explicit derivative thus cancels the generator in \eqref{err}, giving
\[
 |B_j'(s)|\le C_a\big(U_j^{-g-\epsilon}+
 U_j^{-(g+\epsilon)/2}\sqrt{D(f_s)}\big).
\]
This holds locally away from zero. Continuity at zero follows from
conservation and the uniform time continuity of each propagated test.

Fix $0<\delta<1$ and set $d_j=\delta 2^{-j}$. Above speed $8U_j$
the tag must at least halve its speed to reach the terminal support.
By the halving estimate after Lemma~\ref{clock}, the propagated test
has modulus at most $d_j/2$ outside the ball of radius
\[
 L_j=C_a(U_j d_j^{-1/g}+d_j^{-1})
\]
for sufficiently large $C_a$. When $|B_j(s)|>d_j$, at least $d_j/2$
energy therefore lies in this ball. Choose $C_a\ge8$.
On the part $E_{jk}$ of $(2^{-k-1}T,2^{-k}T]$ where this inequality
holds, Lemma~\ref{observe} gives
\[
 \mathcal H(f_s)\le C_a(1+\log T+j+|\log\delta|+k),\qquad k\ge0.
\]
The same bound holds for $\int_{E_{jk}}D(f_s)\,ds$. Indeed, if this
set has positive measure, take admissible starts in it decreasing to
its essential infimum. Apply \eqref{ent} up to $2^{-k}T$ and use
nonnegativity of relative entropy and monotone convergence.

Integrate the derivative of $\operatorname{sign}(B_j)(|B_j|-d_j)_+$
first away from zero and then down to zero. This loses at most $2d_j$
at the endpoints. On $E_{jk}$ Cauchy--Schwarz bounds the integral of
$\sqrt D$ by the square root of the preceding bound times
$\sqrt T\,2^{-k/2}$. Summing first over $k$, then over $j$, gives
\[
 \sum_j |B_j(T)-B_j(0)|\le4\delta+C_a\left(R^{-\epsilon}+
 R^{-\epsilon/2}\sqrt{1+\log T+|\log\delta|}\right).
\]
The sums converge since the geometric weights dominate $\sqrt k$ and
$\sqrt j$. By dilation of the clock, $B_j(0)$ is the integral of
$h_j(v/U_j)$ against $\eta_T$. Absolute summability follows from the
terminal partition. Send $T$ to infinity before sending $\delta$ to zero.
\end{proof}

Take $T_i\to\infty$, $R_i=T_i^{1/g}$ and a subsequence on which the
initial laws of $|v|/R_i$ under $e_{F^i_0}$ converge to $\rho$ on
$[0,\infty]$. For $t_i/T_i\to\tau>0$ within the solution intervals,
the laws of $|v|/R_i$ under both $e_{F^i_{t_i}}$ and $\eta^i_{t_i}$
converge to $\rho Q_\tau$. Indeed the clock scales by $R_i^g$.
Apply Lemma~\ref{fastsoft} at $t_i$ with tests dilated by
$(t_i/T_i)^{1/g}$. Constants and smooth radial tests vanishing near
zero and constant near infinity suffice by uniform approximation.
By \eqref{atom} the tag mass at zero converges to $p_\rho(\tau)$.
Subtracting this mass from the closed interval upper bound gives
\begin{equation}\label{notags}
 \lim_{a\downarrow0}\limsup_i
 \eta^i_{t_i}\{0<|v|\le aR_i\}=0.
\end{equation}
This argument does not locate the gas energy that converges to zero
on the scaled interval. Speeds one and $\sqrt{R_i}$ both give the same
scaled limit. We next separate these possibilities.

\section{Energy between the two scales}
We move a speed cutoff down to a fixed radius. We choose its speed
so that a collision with a resting partner more than compensates for
the motion. Keeping the size of the tail in the error estimates will
also give moment bounds.

Fix an even integer $P\ge10$. Let $h$ be the primitive from zero of
$x^{P-1}\psi(x)$, normalized to tend to one. Here $\psi$ is smooth,
one near zero, positive below two and zero from two onwards.
Put $m(x)=\min(1,x^P)$. Then $h$ is comparable to $m$ and its first
three log derivatives are bounded by $Cm$. With $A$ acting on radial
tests, choose
\[
 0<\kappa< g\inf_{0<x<2}\frac{-Ah(x)}{x^{1+g}h'(x)}.
\]
Indeed $-Ah$ is strictly positive there since both branches shrink
speed. It is continuous by the angular estimate after \eqref{generator}.
The quotient equals $\lambda(P)/(P x^g)$ near zero and tends to infinity
at two since $-Ah(2)>0$.

For terminal time $t$ and $R\ge2$ set
\[
 U(s)^g=R^g+\kappa(t-s),
\]
\[
 Y(s)=\int h(r/U(s))\,de_{F_s},\qquad
 J(s)=\int m(r/U(s))\,de_{F_s},
\]
where $r=|v|$. Fix $0<b<1$, set $Z(s)=\min(Y(s),1-b)$ and let
$M=\sup_{s_0\le s\le t}Z(s)$ for $0\le s_0<t$.

\begin{lem}\label{descent}
With $\epsilon=(4-g)/4$ and $\eta=1-(g+\epsilon)/(2P)$,
\begin{equation}\label{moving}
 M\le Z(s_0)+C R^{-1} M^{1-(g+1)/P}
 +C_b R^{-\epsilon/2}\sqrt{1+\log R}\,M^\eta .
\end{equation}
Constants can depend on $P$ and the kernel but not on the time interval.
\end{lem}
\begin{proof}
At $x=r/U$ the explicit derivative of the test contributes
$(\kappa/g)U^{-g}xh'(x)$. Adding $r^{-g}Ah(x)$ gives a nonpositive
quantity, also above two. We claim that the remaining error satisfies
\begin{equation}\label{weighted}
 Y'(s)\le C U^{-g-1}J^{1-(g+1)/P}
 +C U^{-(g+\epsilon)/2}J^\eta\sqrt{D(f_s)}.
\end{equation}
The moving test times $r^2$ differs from $r^2$ by a compact smooth
function on each finite interval. Thus conservation and the weak equation
justify differentiation on interior intervals.

Repeat Lemma~\ref{linear} with $m(r/U)$ in place of $m_R(r)$.
On the ball of radius $2r$ the Hessian and third derivative bounds are
$C m(r/U)$ and $C m(r/U)/\min(r,U)$ respectively. For the faster
particle of speed $r$ and a partner of speed $w_0\le r/2$, the error
in replacing the partner by zero is therefore at most
\[
 C r^{2-g}m(r/U)w_0/\min(r,U).
\]
The partner first moment costs at most one. Per unit of fast energy
this leaves $C U^{-g-1}$ above $U$ and $C m(r/U)r^{-g-1}$ below.
For each separate tag subtraction with partner speed at least half the
particle speed, the partner probability costs at most $\min(1,4/r^2)$,
where $r$ now denotes that particle's speed. Thus the cost per unit
energy is at most $C m(r/U)r^{-g-1}$.

For comparable speeds outside the invariant region of Lemma~\ref{linear},
the direct estimate per unit fast energy before partner integration is
at most $C m(r/U)r^{-g}\max(1,r^{(g-2)_+/4})$.
The same partner probability absorbs the extra factor and gives the
same bound. Now use
\[
 m(r/U)r^{-a}\le U^{-a}m(r/U)^{1-a/P}\qquad(0<a<P)
\]
with $a=g+1$ and Jensen's inequality for the energy probability.
This gives the first term in \eqref{weighted}.

Inside the invariant region put $l^2=r^2+w_0^2$. In the squared
integral multiplying dissipation, pass to product energy by dividing
by $r^2w_0^2$. Since both speeds are comparable to $l$, the integrand
is bounded by
\[
 C m(l/U)^2 l^{-4}|u|^{4-g}
 \le C m(l/U)^2 l^{-g-\epsilon}
 \le C U^{-g-\epsilon}m(r/U)^\eta m(w_0/U)^\eta .
\]
Here the first inequality uses the defining restriction on $|u|$.
Apply Jensen to both factors and take the square root. This proves
\eqref{weighted}.

Only times with $Y<1-b$ contribute to $Z'$. At such times $J\le CM$
and at least $b$ energy lies inside speed $2U$. Apply
Lemma~\ref{observe} with radius $\max(2U,4/b)$. For $s\ge1$ divide
the interval into bands $V\le U<2V$, $V=2^j R$, $j\ge0$.
Each has length at most $CV^g$. As in Lemma~\ref{fastsoft}, start
\eqref{ent} at admissible active times approaching their essential
infimum in the band. The integral of $D$ over active times there is
at most $C_b(1+\log V)$. Cauchy--Schwarz bounds the active integral
of $U^{-(g+\epsilon)/2}\sqrt D$ by
$C_b V^{-\epsilon/2}\sqrt{1+\log V}$ in that band.

For $0<s<1$ use intervals $(2^{-j-1},2^{-j}]$ instead. Here $U(s)$
is comparable to $U(0)$ since $U(s)\ge2$. The corresponding bound is
\[
 C_b U(0)^{-(g+\epsilon)/2}2^{-j/2}\sqrt{1+j+\log U(0)}.
\]
Both sums are at most $C_b R^{-\epsilon/2}\sqrt{1+\log R}$ since
$U(0)\ge R$. Finally $\int_0^t U^{-g-1}\,ds\le g/(\kappa R)$.
Integrate up to each time in the interval and take the supremum.
Continuity allows $s_0=0$ by passage from positive times.
\end{proof}

\begin{lem}\label{visible}
In the sequence preceding \eqref{notags}, every narrow limit $F$ of
$F^i_{t_i}$ has energy $p_\rho(\tau)$.
\end{lem}
\begin{proof}
Pass to the convergent subsequence. Every compact continuous test
between zero and $|v|^2$ has limiting integral at most
$(\rho Q_\tau)([0,a])$ for each $a>0$, by the scaled closed interval
bound. Decrease $a$ to zero and exhaust velocity space. This gives
the upper bound and settles the case $p_\rho(\tau)=0$.

Otherwise set $b=p_\rho(\tau)/4$. Take small $0<\zeta<\tau$ and
apply Lemma~\ref{descent} with $t=t_i$ and $s_0=t_i-\zeta T_i$.
At fixed $R$, $U(s_0)/R_i\to(\kappa\zeta)^{1/g}>0$.
The scaled test therefore converges uniformly on the compact speed
interval, with value zero at zero and one at infinity. Consequently
\[
 \limsup_i Y(s_0)\le 1-p_\rho(\tau-\zeta)<1-2b
\]
by continuity for sufficiently small $\zeta$. In \eqref{moving} bound
both powers of $M$ by one. The resulting error $E_b(R)$ tends to zero.
For large fixed $R$ and then large $i$ we get $M<1-b$, so $Z=Y$.
The compact test $r^2(1-h(r/R))$ now gives
\[
 \int r^2(1-h(r/R))\,dF\ge p_\rho(\tau-\zeta)-E_b(R).
\]
Send $\zeta$ to zero and $R$ to infinity. This proves equality.
\end{proof}

For soft Boltzmann potentials, Desvillettes and Mouhot
\cite[Theorem 1.1]{DM} obtain uniform moments of order $s>2$ for
regularized cutoff kernels. They assume a moment of order $2s$ and
weighted $L^2$ control. In Remark~1 they conjecture that even finiteness
of all moments alone does not suffice. Our argument uses the angular
singularity and does not settle their cutoff conjecture.
Carlen, Carvalho and Lu \cite[Theorems 1 and 2]{CCL}
give a linear moment bound and lower bounds from energy tails.
Their radius depends on the initial energy tail through their equation
(1.19). For $-1\le\gamma<0$, their Theorem 3 also gives a weak solution
with $L^1_2$ error $O((1+t)^{-(s-10)/12})$ under their cutoff bounds
and weighted entropy assumption of order $s>10$.
Wang and Li \cite[Theorem 10.1]{WL} bound the energy tail of a single
density in terms of its dissipation when their kernel lower bound is positive.
Our lower bounds in Section 14 use mixtures with a component
centered at speed of order $t^{1/g}$. Here the interval entropy inequality lets us
propagate the moment of order $s=2+q$ without a higher moment.
The introduction of Carlen, Carvalho and Lu~\cite{CCL} says that for soft
potentials ``there is no propagation of higher moments uniformly in time.''
Their linear upper bound does not imply growth. In the more specific
setting below we obtain a uniform bound. We use the noncutoff lower
bound and the entropy inequality from almost every starting time to
every later time. We make no claim here for angular cutoff.

\begin{thm}[Uniform moment bounds]\label{moments}
For each $q>0$ and $0<g<4$, every soft potential entropy solution
on $[0,T]$ satisfies
\[
 \int |v|^{2+q}\,dF_t\le C_q\left(1+\int |v|^{2+q}\,dF_0\right)
\]
for $0\le t\le T$, with no dependence on $T$ or the initial entropy.
\end{thm}
\begin{proof}
Fix $K>q$ and choose even $P\ge10$ so that both $P/(g+1)$ and
$\epsilon P/(g+\epsilon)$ exceed $K$. Set $b=1/2$ and $s_0=0$.
Then $Y\le2Z$ even when clipped. Young's inequality absorbs $M/4$
from each error in \eqref{moving}, leaving at most a constant times
\[
 R^{-P/(g+1)}+\big(R^{-\epsilon}(1+\log R)\big)^{P/(g+\epsilon)}.
\]
Since $U(0)\ge R$ and $h$ is comparable to $m$, we obtain
\begin{equation}\label{tailmoment}
 \int m(r/R)\,de_{F_t}\le C\int m(r/U(0))\,de_{F_0}+CR^{-K}.
\end{equation}
Increase the initial integrand to $m(r/R)$ and integrate against
$R^{q-1}\,dR$ above two. The missing lower interval costs at most
$2^q/q$. Splitting at $R=r$ gives
$\int_0^\infty m(r/R)R^{q-1}\,dR=r^q(1/q+1/(P-q))$.
Tonelli's theorem completes the proof.
\end{proof}

\section{The final time}
\begin{proof}[Proof of Theorem~\ref{entropyprofile} for $\gamma\le0$]
Take $T_i\to\infty$. For soft potentials pass to a subsequence as in
\eqref{notags} and put $p_*=p_\rho(1)$. For Maxwell molecules pass to
a subsequence with $p_i=p(F^i_0,T_i)\to p_*$. Here and below $p_i$
denotes the terminal thermal fraction in either case. For soft potentials
its convergence follows from \eqref{atom}.

\paragraph{Energy in a final interval.}
There are lengths $L_i\to\infty$ with $L_i=o(T_i)$ such that for any
$s_i\in[T_i-L_i,T_i]$, every narrow limit of $F^i_{s_i}$ has energy
$p_*$. For soft potentials take $L_i=\sqrt{T_i}$ and use
Lemma~\ref{visible}. For Maxwell molecules, the independent increment
estimate in Lemma~\ref{maxlemma} gives
$p_i-p(F^i_0,T_i-n)\to0$ for each fixed integer $n>0$.
Choose increasing indices after which the difference is below $1/n$
and $T_i\ge n^2$. Use $L_i=n$ between successive indices. Monotonicity
and Lemma~\ref{maxlemma} give the assertion. This choice works even
when $S_1$ has infinite mean.

If $p_*=0$, tightness and the energy assertion give narrow convergence
at the endpoint to $\delta_0$. Suppose now that $p_*>0$.
Some fixed ball contains at least $p_*/2$ energy throughout the final
intervals for all large $i$. Otherwise choose a subsequence and times
with less than this energy inside balls of radii tending to infinity.
Extract a narrow limit by the second moment bound. Compact truncations
of $|v|^2$ give limit energy at most $p_*/2$, a contradiction.

\paragraph{Entropy without a final dissipation bound.}
Enlarge the ball to meet Lemma~\ref{observe}. Choose an admissible
start in the first unit of each final interval. The observation estimate
and \eqref{ent} bound the total dissipation from there to $T_i$ uniformly.
Since the remaining lengths diverge, we can choose later admissible
starts $s_i$ with $D(f^i_{s_i})\to0$. By Lemma~\ref{zerod} and the
energy assertion every subsequence has a further subsequence converging
in entropy to $\M_{p_*}$. Thus
\[
 \limsup_i H(f^i_{T_i})\le\lim_i H(f^i_{s_i})=H(\M_{p_*}).
\]
Take any narrow endpoint limit $F$. Entropy is lower semicontinuous
here. Indeed relative entropy against the probability density
$c_d e^{-|v|}$ is lower semicontinuous by its variational formula over
bounded continuous functions. The correction involves only the first
absolute moment, which converges by the energy bound. Thus $F$ has a
density. Since its energy is $p_*$, the difference $H(F)-H(\M_{p_*})$
equals its relative entropy against $\M_{p_*}$. This forces equality
and $F=\M_{p_*}$. It also gives endpoint entropy convergence.

For densities $f,k$ the midpoint entropy gap satisfies
\[
 \tfrac12(H(f)+H(k))-H((f+k)/2)
 \ge\tfrac14\int\frac{(f-k)^2}{f+k}\,dv\ge\tfrac18\|f-k\|_1^2.
\]
The first inequality follows from
$(1+x)\log(1+x)+(1-x)\log(1-x)\ge x^2$ by twice differentiating
and taking $x=(f-k)/(f+k)$ where the denominator is positive.
The second follows by Cauchy--Schwarz. For $f=f^i_{T_i}$ and
$k=\M_{p_*}$ the gap tends to zero by lower semicontinuity at the
midpoint. Gaussian densities and their entropies depend continuously
on positive energy in $L^1$ and in $\R$, respectively. This proves
\eqref{strong}. Narrow convergence and uniform first moment tails
give \eqref{bulk} also when $p_*=0$.

\paragraph{Matching the soft tail.}
Only the soft case of \eqref{main} and \eqref{cost} remains.
Write $R_i=T_i^{1/g}$. We can choose $a_i\downarrow0$ so slowly that
$B_i=a_i R_i\to\infty$ and
\begin{align*}
 \eta^i_{T_i}\{0<|v|\le2B_i\}&\to0,\\
 \sup_{\|h\|_6\le1}\left|\int \chi_{B_i} h\,
 d(e_{F^i_{T_i}}-\eta^i_{T_i})\right|&\to0.
\end{align*}
Indeed choose successive fixed $a$ with the limsup in \eqref{notags}
at $2a$ below $1/n$. For each such $a$, apply Lemma~\ref{fastsoft}
to $x\mapsto\chi(|x|/a)h(R_i x)$. Its norm through order six is
uniformly bounded by log translation. Switch to this $a$ only once
both errors stay below $2/n$ and $aR_i\ge n$.

Use $X,Z$ from \eqref{proxy} and take $Y=Z$ when $Z\ne0$ and $Y=X$
otherwise. The first estimate implies $\PP(Z\ne0)=o(1)$ by splitting
at $2B_i$. It also gives $\eta^i_{T_i}\{|v|>1\}=1-p_i+o(1)$.
Thus $Y$ tends narrowly to $\M_{p_*}$ and its second moment tends to
one. Its selected energy with multiplier $\chi_{B_i}$ tends to $1-p_*$
since the Gaussian energy beyond $B_i$ vanishes uniformly. The second
estimate therefore gives the comparison in Lemma~\ref{match} with
the law of $Y$, as the Gaussian contribution is negligible there too.
This proves \eqref{main} since $\mathbb E|Y-X-Z|^2=p_i\PP(Z\ne0)$.
The correlation bounds in Theorem~\ref{prof} use only independence,
$\mathbb E|Z|^2\le1$ and $\PP(Z\ne0)=o(1)$. Here the energy of $X+Z$
is $1+o(1)$ rather than exactly one, so the same expansion proves
\eqref{cost}. Every sequence admits the subsequences used above.
This gives the stated uniformity.
\end{proof}

\section{Hard potentials: energy returns from high speeds}

Under their cutoff hard potential hypotheses, Lu and Mouhot
\cite[Corollary 1.9(ii)]{LM} proved rigidity for conservative measure
strong solutions on a past half-line. Part (iii) gives the eternal case.
Moment production also holds beyond cutoff. Under their hypothesis (H1),
Lu and Mouhot \cite[Theorem 1.3(c)]{LMI} construct conservative weak
solutions from finite energy measures with bounds on all polynomial
moments at positive times. For noncutoff hard potentials in dimension
three, Tristani \cite[Theorem 1.1]{Tri} proves exponential convergence
in $L^1$ for smooth solutions under her kernel assumptions. The theorem
does not state a uniform prefactor over all normalized data.
Here we give no rate. Instead we obtain convergence uniformly over
our entropy class without a common initial entropy bound or a moment
above the energy. Rigidity follows directly from this uniformity.

\begin{thm}\label{hard}
Fix $0<\gamma<2$ and a kernel satisfying \eqref{angle}, \eqref{angular}
and $\int\theta^{2-\gamma}\beta(d\theta)<\infty$. Uniformly over
normalized entropy solutions on $[0,T]$,
\[
 \mathcal H(f_T)+\|f_T-\M_1\|_1+W_2(f_T,\M_1)\longrightarrow0
 \qquad(T\to\infty).
\]
In particular every normalized ancient entropy solution equals $\M_1$.
\end{thm}

The collision rate at speed $R$ gives a factor $R^\gamma$.
We use this factor to sum the time spent by energy in successive shells.
At $\gamma=0$ the sum in this argument diverges.

\begin{proof}
Write $E_t(L)=\int_{|v|\ge L}|v|^2 f_t(v)\,dv$. For every unit interval
$I\subset[0,T]$ we first show that, for large $L$,
\begin{equation}\label{hardtail}
 \int_I E_t(L)\,dt\le C(L^{-\gamma}+L^{-1}).
\end{equation}
Choose a smooth $\Phi$ with $\Phi(0)=0$ and nonincreasing derivative
equal to one through $1$ and zero above $4$. Put
$P(x)=R^2\Phi(x/R^2)$ and $\psi(v)=P(|v|^2)$. Subtracting a constant
gives a compact test. Its Hessian is uniformly bounded. Taylor expansion
and transverse averaging as in \eqref{increment} give
\[
 |u|^\gamma|\mathbb E_\omega\Delta\psi|
 \le C|u|^\gamma\min(R^2,|u|^2\theta^2)
 \le C R^\gamma |u|^2\theta^{2-\gamma}.
\]
Thus the weak equation gives an absolutely continuous expectation.
Order the speeds $r=|v|\ge b=|w|$. Pairs with $b\ge R/8$ cost at most
$CR^{\gamma-2}$ after integration, since $|u|^2\le4r^2$ and the partner
mass is at most $64/R^2$.

Suppose $b<R/8$. Write $c=\cos(\theta/2)$ and $s=\sin(\theta/2)$.
The outgoing squared speeds are
\[
 c^2r^2+s^2b^2+Z,\qquad s^2r^2+c^2b^2-Z,
 \qquad Z=2cs|u|w\cdot\omega.
\]
Here $\mathbb E_\omega Z=0$ and $|Z|\le2csrb$ since
$|u|^2|w_\perp|^2=r^2b^2-(v\cdot w)^2$ for projection onto $u^\perp$.
With $Z$ set to zero, concavity gives a nonnegative pair increment:
each argument is a convex combination of the incoming energies.
For $r\le8R$, Taylor's formula with $\|P''\|_\infty\le C/R^2$
therefore bounds the mean increment below by $-C\theta^2 b^2$.
For $r<R/2$ the increment vanishes by energy conservation.
The negative contribution thus costs at most $CR^{\gamma-2}$,
using the mass above $R/2$ and the second moment of the partner.

For $r>8R$ the first outgoing speed exceeds $2R$ since it is at least
$cr-sb$. Its test value does not change. The second speed lies between
$sr-cb$ and $sr+cb$. For $sr\ge R/2$ it exceeds $b$.
Otherwise its test is quadratic and the mean gain is $s^2(r^2-b^2)$.
Fix an angular interval of positive measure away from zero and choose
$K>8$ so that $Ks\ge4$ there. For $KR\le r<2KR$ the gain on this
interval is at least $R^2-b^2$. The available partner mass is at least
$1-64/R^2$. Since $|u|\ge r/2$ there, for some $a>0$ and all large $R$,
\[
 \frac{d}{dt}\int\psi f_t\,dv\ge
 a R^\gamma\big(E_t(KR)-E_t(2KR)\big)-CR^{\gamma-2}.
\]
The expectation lies in $[0,1]$. Integrate over $I$, divide by
$aR^\gamma$ and sum over $R=2^j L/K$, $j\ge0$. This proves
\eqref{hardtail}, even with $L^{-2}$ in place of $L^{-1}$.

Fix $L\ge8$ so that the right side of \eqref{hardtail} is below $1/4$.
For at least half of each unit interval the ball of radius $L$ contains
half the energy. There \eqref{Hbound} gives
$1+D(f_s)\ge A e^{\lambda H_s}$ with $H_s=\mathcal H(f_s)$ and fixed
$A,\lambda>0$. Take $I=[t-1,t]$. If $A e^{\lambda H_t}\ge2$, then
\eqref{ent} and the primitive estimate in Lemma~\ref{observe}'s proof give
\[
 A/4\le\int_I e^{-\lambda H_s}D(f_s)\,ds\le e^{-\lambda H_t}/\lambda.
\]
Thus $H_t$ is uniformly bounded for $t\ge1$ in either case.

Start \eqref{ent} at a good time in $[1,2]$. Then
$\int_2^T D(f_s)\,ds\le C$. For $T\ge3$, cover $[2,T]$ by unit intervals
with overlap at most two. By \eqref{hardtail} the mean of
\[
 (T-2)D(f_s)+\sum_{j\ge0}2^{j\min(1,\gamma)/2} E_s(2^j L)
\]
is bounded independently of $T$. Choose a good starting time there
with this sum at most twice the bound. Along any sequence $T\to\infty$
the selected laws have uniformly vanishing energy tails and dissipation
tending to zero. A fixed larger ball thus satisfies Lemma~\ref{coerce}
with $b=1/2$. Lemma~\ref{zerod} gives a subsequence converging in entropy
to a Gaussian, necessarily $\M_1$ by the tail bound and $L^1$ convergence.
By \eqref{ent}, $H_T\to0$ along that subsequence, hence uniformly by
the arbitrary choice of sequence. The entropy midpoint bound gives
$L^1$ convergence. Couple the common density identically and the residuals
independently. The common density recovers the Gaussian energy on each
fixed ball, so both residual energies tend to zero. This proves the
$W_2$ claim. Taking arbitrarily long intervals ending at any fixed time
proves rigidity.
\end{proof}

\section{The Landau equation}

Here the speed of the surviving tag follows a deterministic path.
Only its direction and its time of absorption remain random.
We derive this description directly from the Landau equation.

Fix $0<g<4$. Put $z=|v-w|$, $k=(v-w)/z$, $V=(v+w)/2$ and
$P_k=I-kk^t$. At fixed $V,z$ set
\[
 Q(k)=\sqrt{f(v)f(w)},\qquad B(k)=\psi(v)+\psi(w),
 \qquad v,w=V\pm zk/2.
\]
Use spherical derivatives in $k$. We retain the continuity, density,
normalization and entropy requirements of the Boltzmann entropy class,
including \eqref{ent} with the following dissipation and weak equation:
\begin{align*}
 D_L(f)&=8\iint z^{-g}|\nabla_k Q|^2\,dv\,dw,\\
 \frac{d}{dt}\int\psi f_t\,dv
 &=-4\iint z^{-g} Q\nabla_k Q\cdot\nabla_k B\,dv\,dw.
\end{align*}
Take $D_L=\infty$ if $Q$ lacks spherical $H^1$ regularity on a set of
positive $(V,z)$ measure. Use the equation in time distributions for
smooth compact tests. For smooth positive densities this is the Landau
matrix $z^{2-g}P_k$: the projected difference of log gradients is
$4\nabla_k Q/(zQ)$, and that of test gradients is $2\nabla_k B/z$.
Multiplying these differences against $-z^{2-g}Q^2/2$ gives the weak
form, and taking the log gradient twice gives the entropy loss.

\begin{thm}\label{landau}
Fix $d\ge2$ and $0<g<4$. For Landau entropy solutions on $[0,T]$,
\eqref{main}--\eqref{cost} hold uniformly with the tag below, and
\eqref{strong} holds uniformly on $p\ge p_0$ for each fixed $p_0>0$.
Every ancient Landau entropy solution equals $\M_1$. The moment bound
of Theorem~\ref{moments} holds for every $q>0$ with a constant depending
only on $d,g,q$.

For a tag starting at $rn$, $r>0$, put
\[
 r_t=(r^g-g(d-1)t)_+^{1/g}.
\]
If $r_t=0$ the tag is at zero. For $r_t>0$ it survives with probability
$(r_t/r)^2$. On survival its speed is $r_t$ and its direction has
the spherical heat law from $n$ at time $\log(r/r_t)/(d-1)$, with
generator $\Delta_{\mathbb S^{d-1}}$. On absorption the tag is at zero,
which is absorbing. In particular the surviving fraction for Coulomb
interactions in dimension three is $(1-6t/r^3)_+^{2/3}$.
\end{thm}

For the three-dimensional Coulomb equation, Titov~\cite{Titov}
claims a proof of Silvestre's Conjecture~7.5~\cite{Silvestre}.
This concerns rigidity for smooth ancient
solutions with $0\le f\le1$ and $\int f_t(v)(1+|v|^2)^{-1/2}\,dv<\infty$
at each time. That claim does not assume finite mass or energy.
We require conservation and the interval entropy inequality instead
of smoothness and a uniform density bound.

For comparison, Carrapatoso, Desvillettes and He \cite[Lemma 8]{CDH}
give a bound growing at most linearly in time for moments of order
above two. They treat three-dimensional global $H$-solutions or weak
solutions with finite initial moment, mass, energy and entropy for
$2\le g<4$. Their Lemma 7 gives linear growth also for $0<g\le2$.
Their Corollary 7.1 propagates a uniform stretched exponential moment
of order $g\le s<2$ when it is finite initially.

For Coulomb interactions their estimates already control some lower
moments uniformly. Suppose their Theorem 2 gives relative entropy
$O((1+t)^{-\beta})$ and Lemma 8 gives a moment of order $\ell$
bounded by $C(1+t)$. For $2<k<\ell$, split the moment of order $k$
at radius $R=(1+t)^{1/(\ell-k)}$. The outer part is at most
$C(1+t)R^{k-\ell}=C$. Inside the ball, Pinsker's inequality bounds
the difference from the Gaussian integral by
$CR^k(1+t)^{-\beta/2}$. Thus $k/(\ell-k)\le\beta/2$ suffices.
Our bound needs only the initial moment of the same order $k$.

For $0<g<2$ in three dimensions, Carrapatoso
\cite[Proposition 4.3(1)]{Ca} already proved a uniform bound of order
$\ell>2$ for global weak solutions bounded in $L^1_2\cap L\log L$.
In our notation he assumes initial moments of orders $2\ell$ and
$k+8+3g/4$ for some $k>11g/2$. For our entropy solutions,
the initial moment of order $\ell$ suffices.
For three-dimensional Coulomb solutions, Feng and Wang
\cite[Lemma 2.1]{FW} state uniform polynomial moment bounds under
Gaussian and regularity assumptions on the data.
Our uniform polynomial estimate uses \eqref{ent} on subintervals
and requires no initial exponential moment.

\begin{proof}
We check the inputs to the soft potential proof in turn.

\paragraph{Pair formula.}
For compact tests $|\nabla_k B|\le C\min(z^2,z)$, so the weak form
costs at most $C\sqrt{D_L}$ by Cauchy--Schwarz and the energy bound.
Since $dv\,dw=dV\,z^{d-1}dz\,dk$ with surface area $dk$, we can
integrate by parts on any annulus in $z$ with further restrictions on
$V,z$ alone. Indeed $Q^2\in W^{1,1}$ on almost every sphere by
$H^1$ approximation. The result is half the integral of $Q^2$ times
\[
 \begin{aligned}
 K(v,w)&=4z^{-g}\Delta_k B\\
 &=z^{2-g}P_k:(D^2\psi(v)+D^2\psi(w))\\
 &\quad -2(d-1)z^{1-g}k\cdot(\nabla\psi(v)-\nabla\psi(w)).
 \end{aligned}
\]
The second equality sums the second derivatives along unit great
circles in an orthonormal tangent frame. It also checks the grazing
normalization. At fixed $V,z$, the mean increment of $B$ at angle
$\theta$ is $\theta^2\Delta_k B/(2(d-1))+O(\theta^3)$ by Taylor's
formula and transverse symmetry. Angular measures on $(0,\delta]$
with second moment $8(d-1)$ thus give $K$ in the limit after weighting
by $z^{-g}$. This calculation concerns tests, not convergence of solutions.

\paragraph{Tag.}
For $\psi(v)=r^2 h(v)$, $r=|v|$, with the weighted tests of
Lemma~\ref{linear}, both derivatives through order two vanish at zero.
Using $r^2P_n:D^2\psi=(d-1)r\partial_r\psi+\Delta_n\psi$ gives
\[
 K(v,0)=r^2 L_Lh(v),\qquad
 L_L=r^{-g}A_L,\qquad
 A_L=\Delta_n-(d-1)\partial_{\log r}-2(d-1).
\]
This generator acts on tests vanishing at zero. Along the stated radial
path, $\int_0^t r_s^{-g}\,ds=\log(r/r_t)/(d-1)$ before extinction.
The heat times add and the survival probabilities multiply. Differentiating
the resulting semigroup gives $L_L$, with killing rate $2(d-1)r^{-g}$.
Survival tends continuously to zero at extinction.

For the annular tests of Lemma~\ref{fastsoft}, on the active region
$r_t\ge1$ we have $(r/r_t)^g\le1+g(d-1)t$. The first log derivative
of $\log r_t$ is $(r/r_t)^g$ and higher ones are polynomials in that ratio.
Rotations commute with heat flow, which contracts the supremum norm.
Each heat time derivative costs two angular derivatives. Thus six bounded
derivatives give the three required bounds on bounded time intervals.
For each smooth annular test the time derivative also exists continuously
in the three-derivative norm by the same formula with higher derivatives.
The propagated test vanishes below the original inner radius.
For a test supported at speeds in $[1,4]$, it also vanishes when
$r^g>4^g+g(d-1)t$. Indeed a surviving tag then has speed above four,
and an absorbed tag contributes zero. This replaces the halving estimate
in Lemma~\ref{fastsoft} since the scaled times there are bounded.
At any
positive scaled time the absorption probability extends continuously to
the compactified initial speed interval, with values one and zero at its
ends. This remains true jointly with time away from time zero.
The explicit radial formula gives the same continuity for every continuous
radial test with a limit at infinity. These facts give the scaled limit
and \eqref{notags} by the same subtraction of the atom at zero.

\paragraph{Errors and moving cutoff.}
Put $l^2=2|V|^2+z^2/2$. In the invariant region $U$ of
Lemma~\ref{linear} keep the gradient form, since $K$ alone need not
be integrable at the diagonal. With Hessian bound $C m_R(l)$,
$|\nabla_k B|\le C m_R(l)z^2$. Cauchy--Schwarz leaves precisely
\[
 C\sqrt{D_L}\left(\iint_U Q^2 m_R(l)^2 z^{4-g}\,dv\,dw\right)^{1/2}.
\]
Outside $U$ use $|K|\le C m_R(l)z^{2-g}$ from the pair formula.
For $b=|w|\le r/2$, differentiate $K(v,sw)$ for $0\le s\le1$.
Here $z\asymp r$, $|z'|\le b$ and $|k'|+|P_k'|\le Cb/r$.
With Hessian and third derivative bounds $H,J$ on the ball of radius
$2r$, the gradient difference costs $CHr$ and its derivative costs $CHb$.
Both terms of the pair formula therefore give together
\[
 |K(v,w)-K(v,0)|\le C r^{2-g}(Hb/r+Jb).
\]
These are the bounds used before shell summation in \eqref{err} and
\eqref{weighted}, also with $m(l/U(s))$ for the moving test.
The same integrable shell bounds remove the annular restrictions.
For tests of quadratic growth one can first cut off at large speed:
the cutoff preserves the Hessian and third derivative estimates by the
product rule, since the test and its gradient grow at most quadratically
and linearly. The displayed bounds then give dominated convergence on
intervals of finite dissipation. Finally, for the increasing radial cutoff,
$-A_L h=(d-1)(xh'+2h)$ dominates $(\kappa/g)x^{1+g}h'$ if
$0<\kappa<g(d-1)2^{-g}$, since $h'=0$ above two.

\paragraph{Entropy and compactness.}
For a uniform orthonormal pair $(k,\omega)$ put
$k_s=k\cos s+\omega\sin s$. Frame invariance gives
\[
 \mathbb E|Q(k_\theta)-Q(k)|^2
 \le \theta\int_0^\theta\mathbb E|\nabla Q(k_s)\cdot k_s'|^2 ds
 =\frac{\theta^2}{d-1}\mathbb E|\nabla Q(k)|^2.
\]
Approximation proves this for $H^1$ functions since both endpoints are
uniform. Integrating with $W(z)\le z^{-g}$ gives the product estimate
before \eqref{one} for both angular bands with $C\delta^2 D_L$.
This implies the required estimate for any fixed $0<\nu<2$.
For Lemma~\ref{zerod}, average instead over an independent uniform
second direction, using its angle distribution on $[0,\pi]$.
On $z\le N$ the integrated squared difference costs at most $CN^g D_L$.
Convergence of densities in $L^1$ implies convergence of product square
roots in $L^2$ by $(\sqrt a-\sqrt b)^2\le|a-b|$. Thus at vanishing
dissipation the limit product is direction independent for every integer
cutoff $N$, which gives the same Gaussian characterization.

The compact cutoff estimate in Lemma~\ref{observe} follows from the
gradient form above, uniformly for its scaled tests since their Hessians
are bounded and their gradients grow at most linearly. Indeed for $z>1$
use $|K|\le Cz^{2-g}$ instead, and for $z\le1$ use the gradient form.
This gives $C(1+\sqrt{D_L})$. Thus the entropy bound, fast comparison,
moving cutoff and moment recurrence apply without a change of powers.
The endpoint and transport arguments now use only those estimates,
\eqref{ent} and the tag law. This proves Theorem~\ref{landau}.
\end{proof}

\section{The energy that determines the rate}
Fix $0<g<4$ in either soft equation. Fix $q>0$ and assume
$\int |v|^{2+q}f_0(v)\,dv\le L$. All errors below are uniform at fixed
kernel, dimension, $q$ and $L$. Write
\[
 B=T^{1/g},\quad A=B^{-q},\quad
 d_t=\int S(t/|v|^g)\,de_{F_0}(v),
\]
where $S$ is the survival probability from unit speed. The subscript
distinguishes the surviving tag mass $d_t$ from the dimension $d$.
We need an error smaller than $A$,
even when this mass tends to zero.

For Boltzmann, $S(z)=\PP(I_g>z)$ and
\[
 \mathbb E I_g^n=n!\prod_{j=1}^n\lambda(gj)^{-1}.
\]
Indeed order the $n$ integration times in the power of the clock integral.
By independent increments and \eqref{lap}, the successive gaps give
exponential factors with rates $\lambda(gn),\ldots,\lambda(g)$.
For Landau, $S(z)=(1-g(d-1)z)_+^{2/g}$. Thus in both cases
$z^{q/g}S(z)$ is continuous and vanishes at zero and infinity. Put
\[
 C_{g,q}=\max_{z>0}z^{q/g}S(z).
\]
Integrating against $|v|^q de_{F_0}$ gives $d_T\le LC_{g,q}A$ and
\begin{equation}\label{slowchange}
 0\le d_{(1-\zeta)T}-d_T\le A\omega(\zeta),\qquad
 \omega(\zeta)=L\sup_{z>0}z^{q/g}|S((1-\zeta)z)-S(z)|\to0
\end{equation}
as $\zeta\downarrow0$, by uniform continuity in log coordinates.

\begin{lem}\label{precision}
For each $0<\delta<1/g$ and $R=T^\delta$,
\[
 \int_{|v|\ge R}|v|^2 f_T(v)\,dv=d_T+o(A),\qquad
 W_2^2(F_T,\M_1)\ge d_T-o(A).
\]
\end{lem}
\begin{proof}
Choose $K>q/(g\delta)$ and then even $P$ as in Theorem~\ref{moments}
for this $K$. Use the same $P,\kappa$ throughout. Write
$J_U(s)=\int m(|v|/U)\,de_{F_s}$ with $m(x)=\min(1,x^P)$.
By \eqref{tailmoment}, for $U\ge2$,
\[
 J_U(s)\le C\big((U^g+\kappa s)^{-q/g}+U^{-K}\big).
\]
The moment bound puts half the energy in a fixed ball at every time.
Hence Lemma~\ref{observe} and \eqref{ent} give
$\int_0^T\sqrt{D(f_s)}\,ds\le C\sqrt T$ for $T\ge2$, using $D_L$
for Landau. Indeed start in $[1/2,1]$ for the part after one.
On $[2^{-j-1},2^{-j}]$ start in the preceding smaller dyadic interval.
Cauchy--Schwarz bounds the cost by $C2^{-j/2}\sqrt{1+j}$.

First compare at speed $B$ at time $t\in[T/2,T]$. For a smooth radial
test $a$ constant at infinity and zero near zero, we claim
\begin{equation}\label{finecompare}
 \int a(|v|/B)\,(e_{F_t}-\eta_t)(dv)=o(A).
\end{equation}
Use the backward test $Q_{(t-s)/T}a$ at scale $B$. Its value and first
three log derivatives are bounded by $C_a m$ by the tag estimates,
since speeds never increase. To use only annular tests, first replace
$a(x)$ by $a(x)(1-\chi(x/N))$ for $N\ge1$. The first six log derivative
bounds are uniform in $N$. Thus the comparison below holds with the
same bound for each cutoff. Bounded convergence on the two endpoint
measures then removes the cutoff.
The generator cancels the time derivative. The absolute errors in the
proof of \eqref{weighted} apply without the sign condition on the test:
that condition concerned only the generator and the moving radius.
Since $J_B\le CA$, the integrated error divided by $A$ is at most
\[
 C_a\left(B^{-1}A^{-(g+1)/P}
 + B^{-\epsilon/2}A^{-(g+\epsilon)/(2P)}\right).
\]
Both terms vanish even with $R$ replacing $B$ by our choice of $P$.
Continuity at zero allows integration from positive starts tending to zero.

Take $0\le a\le1$ zero below $b$ and one above $2b$ at $t=T$.
The missed positive tag mass is at most
\[
 LA\sup_{x>0}x^{-q}\PP_x(0<r_1\le2b),
\]
where the subscript denotes initial speed. The supremum tends to zero:
at the ends use $x^{-q}S(x^{-g})$ and $x^{-q}$, respectively.
On compact interiors take a convergent sequence of initial speeds.
Apply the closed set bound on $[0,c]$ for each $c>0$, subtract the
converging atom at zero and let $c\downarrow0$. Since $R/B\to0$,
\eqref{finecompare} gives the lower energy bound.

For the reverse inequality move the cutoff of Lemma~\ref{descent}
from $s_0=(1-\zeta)T$ to $T$ with final radius $R/2$, $0<\zeta<1/2$.
Throughout this interval $J_{U(s)}(s)\le CA$. Integrate \eqref{weighted}
without clipping. We have $\int_{s_0}^T U^{-g-\alpha}\,ds\le C_\alpha
R^{-\alpha}$ for $\alpha>0$ by substitution. Use $\alpha=1$ for the
first term and $\alpha=\epsilon$ after Cauchy--Schwarz for the second,
since $\int_{s_0}^T D\,ds\le C$. This gives the same relative error
bound with $R$ replacing $B$. At $s_0$, $U(s_0)/B\to(\kappa\zeta)^{1/g}$.
Multiply the initial moving test by $a(|v|/B)$ as above. This costs
at most $C_\zeta b^{P-q}A$ by the propagated moment and $h(x)\le Cx^P$.
The product satisfies \eqref{finecompare} with uniform bounds for fixed
$b,\zeta$, and its tag integral is at most $d_{s_0}$. The final moving
test equals one above $R$. Use \eqref{slowchange}, taking $T\to\infty$,
then $b\downarrow0$, then $\zeta\downarrow0$.

Finally couple $X\sim F_T$ and $Y\sim\M_1$ arbitrarily. On $|X|\ge R$,
$|Y|\le\sqrt R$ the cost is at least $(1-R^{-1/2})^2|X|^2$.
By H\"older the omitted energy is at most
$C\PP(|Y|>\sqrt R)^{q/(2+q)}=o(A)$. This proves the transport bound.
\end{proof}

\subsection{A Gaussian fit for the bulk}
The tail carries little mass compared with its energy. We exploit this
difference by fitting a Gaussian before estimating the entropy. The fit
allows a change of temperature, so the lost energy does not enter twice.

\begin{lem}\label{fit}
For a probability density $f$ sufficiently close to $\M_1$ in $L^1$,
there is an isotropic
Gaussian probability density $G$ with free center and variance such that
for all $J\ge1$,
\[
 \|\sqrt f-\sqrt G\|_2^2\le C\left(J^g D(f)+\int_{|v|>J} f(v)\,dv\right).
\]
The parameters converge to those of $\M_1$ as $f\to\M_1$.
Here and below $D$ means $D_L$ in the Landau case.
\end{lem}
\begin{proof}
Let $\Pi$ average the relative direction at fixed sum and relative speed.
This is an orthogonal projection for Lebesgue measure and for $G\otimes G$.
For independent $V,W$ of law $G$ we first prove
\begin{equation}\label{gap}
 \|(1-\Pi)(h(V)+h(W))\|_2^2\ge c\|h(V)\|_2^2
\end{equation}
when $h$ is orthogonal to $1,v_1,\ldots,v_d,|v|^2$ in $L^2(G)$.
Translate and scale to standard Gaussians. Take an independent Haar
orthogonal matrix $O$ and set $C_O=(I+O)/2$. The new first velocity is
$V'=C_OV+(I-C_O)W$. By projection, exchange symmetry and invariance
under $O\mapsto-O$, the left side is
$2\mathbb E h(V)^2-4\mathbb E[h(V)h(V')]$.

Condition on $O$. In Hermite degree $n$ the correlation acts by
$C_O^{\otimes n}$ on symmetric tensors, up to transposition.
Indeed the expectation of the two generating functions
$\exp(s\cdot V-|s|^2/2)$ and $\exp(t\cdot V'-|t|^2/2)$ multiplied
together is $\exp(t\cdot C_Os)$. Comparing coefficients and polarizing
gives the assertion, with the same factor $n!$ in the norm by taking
$O=I$. Different degrees are orthogonal. Polynomials are dense since
orthogonality to them forces the entire Gaussian Laplace transform of
the weighted function to vanish, hence also its Fourier transform.

For degree two the average sends a symmetric matrix $B$ to
$(B+I\operatorname{tr}(B)/d)/4$ by orthogonal invariance. Only the
traceless part remains. For $n\ge3$ diagonalize the normal matrix $C_O$
over $\mathbb C$. Each tensor eigenvalue in modulus is at most
\[
 \|C_O\|_{\rm op} (|\lambda_1|^2+|\lambda_2|^2)/2,
\]
where $\lambda_1,\lambda_2$ are the eigenvalues on its first two factors.
Thus the absolute quadratic form is bounded by that of
$\|C_O\|_{\rm op} C_O^* C_O$ acting on the first factor, averaged
with the same operator on the second. Its expectation on one factor
is scalar by conjugation invariance, with scalar
\[
 \tfrac12-d^{-1}\mathbb E[(1-\|C_O\|_{\rm op})
                  \operatorname{tr}(C_O^* C_O)]<\tfrac12.
\]
Indeed $\mathbb E O=0$, and the subtracted integrand is positive near
the negative of a small nonidentity plane rotation. This proves \eqref{gap}.

Minimize $\|u-b\sqrt G\|_2$ for $u=\sqrt f$ on a small closed parameter
ball about $(1,\M_1)$ with positive amplitude and variance. Since
$u\to\sqrt{\M_1}$ in $L^2$, compactness and uniqueness at the limit
put every minimizer in the interior near $(1,\M_1)$. Differentiating
in amplitude, center and variance gives the orthogonality in \eqref{gap}
for $h=(u-b\sqrt G)/\sqrt G$. Put $e=\|u-b\sqrt G\|_2$.
The product $\sqrt{G\otimes G}$ is invariant. Expanding $u\otimes u$
and applying \eqref{gap} to the linear part gives
\[
 \|(1-\Pi)(u\otimes u)\|_2\ge b\sqrt c\,e-e^2.
\]
Absorb $e^2$ for small $e$ and use $|1-b|\le e$.

On $|v-w|>2J$ the squared projection error costs at most twice the
mass outside $J$ by contraction on this invariant set. On the complement
it costs $CJ^gD(f)$. For Landau this follows from the independent
direction estimate in Theorem~\ref{landau}. For Boltzmann use
$(x-y)\log(x/y)\ge4(\sqrt x-\sqrt y)^2$. By \eqref{angular} the angular
measure dominates surface measure at distances below $\theta_0$.
Cover the sphere by finitely many open caps of smaller diameter.
Each cap variance integral equals the double integral of squared
differences divided by twice the cap area. For intersecting caps the
squared difference of their means is bounded by twice the sum of their
variance integrals divided by the overlap area. The overlap graph is
connected, so summing along paths to one fixed cap controls global
variance. Integration over the invariant variables proves the bound.
\end{proof}

\begin{thm}\label{sharp}
Under the moment bound at the start of this section, uniformly,
\[
 \mathcal H(f_T)=\tfrac d2 d_T+o(A),\qquad
 W_2^2(F_T,\M_1)=d_T+o(A).
\]
\end{thm}
\begin{proof}
Choose $\delta>0$ with $(2+2g)\delta<1/2$, and set $R=T^\delta$,
$J=R^2$. Uniformly on $T/2\le s\le T$, Lemma~\ref{precision} gives
energy $d_s+o(A)$ beyond either radius. Indeed squeeze each radius
between two slightly different powers of $s$. Since $d_s=O(A)$,
\eqref{strong} gives uniform $L^1$ convergence to $\M_1$.
Lemma~\ref{fit} gives, with $f=f_s$,
\[
 \|\sqrt f-\sqrt G\|_2^2\le C(J^g D(f)+A/J^2).
\]
Write $H(f\mid G)=\int(f\log(f/G)-f+G)$. Since $\log(\M_1/G)$ is
a linear combination of the collision invariants,
$H(f\mid G)=\mathcal H(f)+H(\M_1\mid G)$.

Suppose $D(f)\le1$. By \eqref{densitytail} with a fixed ball, the mass
where $f>K$ is at most $CK^{-\alpha}$ for large $K$. Integrating in
$\log K$ gives an upper bound $CK^{-\alpha}(1+\log K)$ for the integral
of $f\log f$ there. Choose $K=T^m$ with $\min(m,m\alpha)>q/g+2\delta+1$.
Inside radius $R$ this high density set costs $o(A)$ in relative entropy:
$|\log G|\le CR^2$ and the set has volume at most $1/K$. Elsewhere
inside the ball use
\[
 x\log x-x+1\le C(1+\log^+x)(\sqrt x-1)^2,
\]
by continuity of the ratio at one and its growth at infinity.
For $x=f/G$ the logarithmic factor costs at most $CR^2$.
Outside the ball the positive part of $f\log f$ costs at most
$o(A)+C(\log T)A/R^2$ by the same density split. The Gaussian mass
there is exponentially small and $-\log G\le(d/2+o(1))|v|^2$ there.
Combining these estimates gives
\begin{equation}\label{nearend}
 \mathcal H(f_s)\le\tfrac d2 d_s+CR^{2+2g}D(f_s)+o(A).
\end{equation}

Start \eqref{ent} at a good time $b\in[T/2,5T/8]$. Choose a good
$s\in[3T/4,T)$ with $D(f_s)\le8\mathcal H(f_b)/T$ by averaging.
Lemma~\ref{observe} gives a uniform bound after time one, so this
dissipation is below one for large $T$. Since $\mathcal H(f_T)\le
\mathcal H(f_s)$, \eqref{nearend} improves any uniform bound $O(T^{-p})$
to exponent $\min(q/g,p+1/2)$. Iteration from zero gives $O(A)$.
Now choose $s$ in the last $T^{3/4}$ units with $D(f_s)\le CA T^{-3/4}$
using the same start. Equations \eqref{nearend} and \eqref{slowchange}
give the desired upper bound at every endpoint.

For the reverse bound multiply $\M_1$ outside radius $R$ by
$\exp((d/2-1/R)|v|^2)$ and renormalize. The log normalizer costs at
most $CR^{d/2}e^{-R/2}$ by splitting the remaining Gaussian exponent
in half. Nonnegative relative entropy against this density and
Lemma~\ref{precision} give $\mathcal H(f_T)\ge(d/2)d_T-o(A)$.

It remains to bound transport from above. We include a proof of the
Gaussian Talagrand inequality~\cite{Tal} $W_2^2(F,\M_1)\le 2H(F\mid\M_1)/d$.
First smooth $V\sim F$ to $aV+\sqrt{1-a^2}Y$ with independent
$Y\sim\M_1$, $0<a<1$. Relative entropy cannot increase: the new
density ratio is the conditional expectation of the old ratio given
the output when the input is Gaussian. Apply Jensen's inequality.
All marginal densities are now smooth and positive.

Transport independent $N(0,1/d)$ coordinates successively by increasing
quantile maps to the conditional laws given earlier output coordinates.
For each such map $t$ and input $X$, change of variables gives conditional
relative entropy
$\mathbb E[d(t(X)^2-X^2)/2-\log t'(X)]$.
Integration by parts gives $d\mathbb E[Xt(X)]=\mathbb E t'(X)$.
Indeed insert $\chi(|X|/n)$, where $\chi$ is smooth, nonincreasing,
one on $[0,1]$ and zero on $[2,\infty)$. The derivative error is bounded by
$C\mathbb E|t(X)|/n$, and monotone convergence applies to $t'\ge0$.
Thus the excess over $d/2$ times the squared cost is
$\mathbb E[t'-1-\log t']\ge0$. Sum the conditional inequalities by
factoring the joint density. Each conditional log ratio has negative
part of expectation at most $1/e$ by $-x\log x\le1/e$, so finite joint
entropy suffices. Let $a\uparrow1$ using mean square convergence and
the triangle inequality. Together with Lemma~\ref{precision} this
proves the transport formula.
\end{proof}

\subsection{The sharp moment budget}
One unit of the moment budget must stay with the bulk. The remaining
budget can concentrate at a single speed on the scale $T^{1/g}$.

\begin{thm}\label{budget}
For $q>0$ and $1<L<\infty$, take both suprema over normalized entropy
solutions of the fixed soft equation with initial moment of order $2+q$
at most $L$. Then
\[
 \lim_{T\to\infty}T^{q/g}\sup W_2^2(F_T,\M_1)
 =\lim_{T\to\infty}\frac{2T^{q/g}}{d}\sup\mathcal H(f_T)
 =(L-1)C_{g,q}.
\]
For Landau the maximizing time $z$ in $C_{g,q}$ satisfies
$g(d-1)z=q/(q+2)$. For $L\le1$ the density class is empty.
\end{thm}
\begin{proof}
Strict Jensen gives the last assertion since a density cannot live on
a sphere. For Landau, logarithmic differentiation of
$z^{q/g}(1-g(d-1)z)^{2/g}$ gives the stated interior maximum.
By Theorem~\ref{sharp} it suffices to optimize $d_T/A$. Write
$m(z)=z^{q/g}S(z)$. Then
\[
 d_T/A=\int |v|^{2+q}m(T/|v|^g)f_0(v)\,dv.
\]
For fixed large $N$ the contribution through speed $N$ tends uniformly
to zero since $m$ vanishes at infinity. Yet this region contains energy
at least $1-LN^{-q}$. Applying Jensen to $|v|^2\mathbf1_{|v|\le N}$
reserves at least $(1-LN^{-q})^{1+q/2}$ of the moment budget there.
Bound $m$ by its maximum elsewhere and let $N\to\infty$.

Conversely fix $0<b<L-1$, a unit vector $n$ and a maximizer $z>0$.
Put $r=(T/z)^{1/g}$ and $p=b r^{-2-q}$. Choose a center from
$\{rn,-rn,an,-an\}$ with probabilities $p/2,p/2,(1-p)/2,(1-p)/2$,
where
\[
 a^2=\frac{1-r^{-2}-b r^{-q}}{1-p}.
\]
For large $T$ this is positive. Add an independent vector $Y/r$ with
$Y\sim\M_1$. The resulting density has mean zero and energy
$pr^2+(1-p)a^2+r^{-2}=1$. Its moment tends to $1+b$ since $a\to1$
and the distant velocities divided by $r$ tend to $\pm n$.
In both expectations a constant times $(1+|Y|)^{2+q}$ dominates the
rescaled integrand. The same domination and continuity of $m$ give
a contribution $b m(z)+o(1)$ to $d_T/A$ from the distant pair.
The existence argument below supplies solutions for each of these
finite mixtures, without a uniform initial entropy bound. Letting
$b\uparrow L-1$ proves the lower bound.
\end{proof}

\section{Existence for the examples}\label{existence}
In dimension three, Guillen and Silvestre \cite[Theorem 1.2]{GS}
already give global classical Landau solutions for these mixtures when
$0<g\le3$. Each mixture has a Gaussian upper bound and finite Fisher
information by convexity. We give a construction for both equations
that also supplies the starting times required in \eqref{ent}.
\begin{thm}
For either soft equation with $0<g<4$, every normalized finite mixture
of nondegenerate isotropic Gaussians with arbitrary centers admits a
global entropy solution. The inequality \eqref{ent} holds also from zero.
\end{thm}
\begin{proof}
The main issue is the entropy at the starting time. Lower semicontinuity
works at the final time but gives the wrong inequality at the start.
We keep enough angular averaging in the approximations to recover strong
compactness at times of bounded dissipation.

\paragraph{Bounded rates.}
Put $z=|v-w|$, $\rho_n(z)=\min(n,z^{-g})$ and $h=e^{-n^3}$.
Use Boltzmann collisions with weight $\rho_n$ and angular measure
$\beta_n=\mathbf1_{[h,\pi/2]}\beta$. For the Landau approximation use
instead constant angular density on $[h,2h]$ with second moment $8(d-1)$.
Write $c_n=n\int d\beta_n$. For fixed $n$ pre-post exchange bounds
both bilinear gain and loss in $L^1$ by $c_n$ times the product norms.
Adding $c_n f$ to the collision operator gives a positive map of mass
$c_n$ on probability densities. Integrate this map against
$e^{-c_n(t-s)}ds$ from zero to $t$ and add $e^{-c_nt}f_0$.
This maps continuous probability paths to themselves and contracts in
the supremum $L^1$ norm for $5c_nt<1$. Iteration gives a global path
$f^n$. The same local iteration works with a fourth moment since
$|v'|^4\le2(|v|^4+|w|^4)$. This inequality and unit mass bound the
moment derivative by $4c_n$ times the moment, so it continues globally.
Pair symmetry gives conservation of momentum and energy.

We need an upper density bound that does not grow exponentially in
$c_n$. Write $M(t)=\|f^n_t\|_\infty$ and denote the loss frequency by
$\ell(v)=\int \rho_n(z)f^n_t(w)\,dw\,d\beta_n$.
In the gain bound $f^n_t(v')$ by $M(t)$. At fixed $v,\theta$ the other
outgoing velocity lies at distance $cz$ from $v$, $c=\cos(\theta/2)$.
Uniform incoming directions and transverse averaging give uniform
directions there by rotation invariance. Radial substitution therefore
bounds the gain by
\[
 M(t)\int c^{-d}\rho_n(z/c) f^n_t(w)\,dw\,d\beta_n
 \le M(t)(\ell(v)+Cn).
\]
Indeed $\rho_n$ decreases and $c^{-d}-1\le C\theta^2$.
This bilinear estimate also gives local existence in $L^1\cap L^\infty$
by contraction on a bounded ball. Compare the equation at $v$ with
$B(t)=M(0)e^{Cnt}$. The loss integrating factor gives
$(M(t)-B(t))_+\le(c_n+Cn)\int_0^t(M(s)-B(s))_+\,ds$.
Thus $M\le B$ globally. Also $f^n_t\ge e^{-c_nt}f_0$.
The Gaussian lower bound now bounds $|\log f^n_t|$ by a quadratic
polynomial on each finite horizon for fixed $n$. The weighted gain
and loss bounds justify integrating the scalar entropy chain rule.
Exchange gives the entropy identity with dissipation $D_n$ formed
using $\rho_n,\beta_n$.

\paragraph{Uniform estimates.}
For $z\ge1$ the angular mean fourth power increment costs at most
$C(|v|^2+|w|^2)z^2\theta^2$ by Taylor expansion. For $z<1$ the raw
increment costs $C(|v|^2+|w|^2)z^2\theta$. Use \eqref{sym} there
with the capped weight. Cauchy--Schwarz and
$(a-a')^2\le(a+a')(a-a')\log(a/a')$ give, for the fourth moment $M_4$,
\[
 M_4'\le C(1+M_4)+C\sqrt{D_n}\sqrt{1+M_4},
\]
since $\rho_n z^4\le1$ below one. Young's inequality and the entropy
identity bound $M_4$ uniformly on each finite horizon. This puts half
the energy in a fixed ball. The same split for compact smooth tests
bounds their expectation derivatives by $C(1+\sqrt{D_n})$.
Thus the expectations have modulus $C(\tau+\sqrt\tau)$ at time lag
$\tau$. Tightness and diagonal extraction on countably many dense tests
and integer horizons give a narrowly continuous limit, with convergence
uniform in time on compact intervals for each test. The fourth moment
bound preserves energy. Lower semicontinuity of relative entropy gives
a density $f_t$ of finite entropy at every time.

\paragraph{Two angular bands.}
Let $E_n(\theta)$ denote the integral of the squared change of
$Q_n=\sqrt{f^n(v)f^n(w)}$ against $\rho_n\,dv\,dw\,d\omega$ at fixed angle.
Then $\int E_n\,d\beta_n\le D_n$. For the Landau approximation the
mean of $E_n$ on $[h,2h]$ is at most $Ch^2 D_n$. Telescoping along
one great circle and using frame invariance gives
$E_n(m\theta)\le m^2 E_n(\theta)$ for positive integers $m$ with
$m\theta\le\pi/2$. For $\delta\ge4h$ split $[2\delta,8\delta]$ into
a bounded number of pieces $[a,5a/4]$ or shorter. Choose an integer
$5a/(8h)\le m\le a/h$. Division by $m$ sends that piece inside
$[h,2h]$ and any density bounded by $C/\delta$ to one bounded by $C/h$.
Hence the mean cost on either band of Lemma~\ref{coerce} is at most
$C\delta^2D_n$. For Boltzmann the retained bands give $C\delta^\nu D_n$
directly. In both cases $W(z)\le\rho_n(z)$.

On a fixed horizon $[0,T]$ the density thresholds $K$ needed in the
proof of \eqref{densitytail} stop at $M(0)e^{CnT}$. Consequently
$\delta=cK^{-1/(4d+4)}\ge4h$ for all these thresholds once $n$ is
large. All fixed small bands for the compactness argument are also
available eventually. Thus whenever $n_j\to\infty$ and $D_{n_j}(t_j)$
stays bounded, Lemma~\ref{coerce}'s proof gives subsequential $L^1$
and entropy convergence of the densities at $t_j$.

For two indices omit times when either dissipation exceeds $B$.
Their measure is at most $2\mathcal H(f_0)/B$. Elsewhere the two
densities approach one another uniformly in $L^1$ as both indices grow.
Otherwise extract offending times tending to a limit. Compactness gives
strong limits for both sequences, and narrow convergence identifies
both with the same density at the limit time. The omitted times cost
at most twice their measure in integrated $L^1$. Sending $B$ to infinity
gives space-time $L^1$ convergence. Extract almost everywhere convergence
on all integer horizons. The products converge in space-time $L^1$
by unit mass, hence $Q_n\to Q$ in space-time $L^2$ on each horizon.

\paragraph{Dissipation in the limit.}
For Boltzmann, exchange preserves null sets for every fixed angle.
Fatou's lemma thus gives the interval dissipation lower bound even for
singular angular measures. For Landau take the probability measure
$\theta^2 d\beta_n/[8(d-1)]$ and average also over the unit tangent
$\omega$ at $k$. With $k_\theta=k\cos\theta+\omega\sin\theta$, put
\[
 Z_n=\frac{Q_n(k_\theta)-Q_n(k)}{\theta},\qquad
 G_n=(d-1)\mathbb E[\omega Z_n].
\]
The tangent covariance is $P_k/(d-1)$. Cauchy--Schwarz in the direction
of $G_n$ gives $|G_n|^2\le(d-1)\mathbb E Z_n^2$. Hence
$D_n\ge8\iint\rho_n |G_n|^2\,dv\,dw$.

Test $G_n$ against a smooth tangent field $X$ compactly supported in
time, $V$ and $0<z<\infty$. Move the forward frame rotation onto
$\omega\cdot X(k)$ by the inverse rotation. The resulting difference
quotient tends uniformly to the negative flow derivative.
The derivative of $\omega$ is $-k$, perpendicular to $X$.
The remaining derivative averages to $\operatorname{div}_k X/(d-1)$
by the tangent covariance. Strong convergence of $Q_n$ therefore gives
$\int G_n\cdot X\to-\int Q\operatorname{div}_k X$ in space-time.
On compact annuli $\rho_n=z^{-g}$ eventually. Weak lower semicontinuity
and exhaustion give $\int_s^t D_L(f_u)\,du\le\liminf_n\int_s^t D_n(u)\,du$
on every interval, also along every subsequence.

\paragraph{Equation and starting times.}
For compact smooth tests the part $z<\eta<1$ costs at most
$C_T\eta^{(4-g)/2}$ in time integral by the squared increment estimate
above. For the limit use the same estimate in the symmetric form or
the Landau gradient form. For $z>N>1$ use the averaged bound $Cz^{2-g}$
and the fourth moment, integrating by parts on Landau annuli.
Between the cutoffs the averaged kernels converge uniformly. For
Boltzmann the error uses the omitted second angular moment. For Landau
use the expansion in Theorem~\ref{landau}. Product convergence passes
the equation there, and spherical integration by parts recovers the
gradient form. Removing the cutoffs proves the weak equation.

Finally Fatou gives $\liminf_n D_n(s)<\infty$ for almost every $s$.
At each such $s$ take a bounded-dissipation subsequence and then one
with entropy converging to $\mathcal H(f_s)$ by the compactness above.
At zero the data already agree. For every $t>s$ use lower semicontinuity
at $t$ and the interval dissipation lower bound along this subsequence
in the entropy identity. This proves \eqref{ent} with one full-measure
set of starting times for all later endpoints.
\end{proof}

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development and checking of the proofs and the
text. The author accepts full responsibility for all mathematical claims
and proofs.

\end{document}